\documentclass[10pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.98in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfcreationdate={D:20261229161900-08'00'},pdfmoddate={D:20261229161900-08'00'}}
\hypersetup{pdftitle={Tournaments with large domination number},pdfauthor={Bowen Li}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathcal C}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ind}{\mathbf 1}
\title[Tournaments with large domination number]{Tournaments with large domination number}
\author{Bowen Li}
\thanks{University of Illinois Urbana-Champaign, Urbana, Illinois, USA.
Email: \href{mailto:bowenl6@illinois.edu}{\texttt{bowenl6@illinois.edu}}.}
\thanks{Supported by NSF grant RTG DMS-1937241 and UIUC Campus Research
Board RB24012.}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
\begin{abstract}
Let $f(k)$ be the least order of a tournament with domination
number greater than $k$. We~prove~that
\[
                         f(k)=O\left(k^{3/2}2^k\right),
\]
improving the classical upper bound $O(k^2 2^k)$ of Erd\H os.
\end{abstract}
\AddToHook{cmd/@settitle/before}{\global\topskip=16pt\relax}
\maketitle
\vspace{-21pt}

\section{Introduction}
A tournament is an orientation of a complete graph. We say that
$x$ \emph{beats} $y$ if the edge is directed from $x$ to $y$.
A set $D$ is \emph{dominating} if every vertex outside $D$ is
beaten by some member of $D$. The \emph{domination number} of a
tournament is the minimum size of a dominating set.

For a positive integer $k$, let $f(k)$ be the least order of a
tournament with domination number greater than $k$. Equivalently,
$f(k)$ is the least $N\ge k$ for which some tournament on $N$
vertices has Sch\"utte's property $S_k$, namely that every $k$-set
has a \emph{common in-neighbor}, a vertex outside the set that beats
all its members. Indeed, a set fails to dominate precisely when it
has a common in-neighbor, and every superset of a dominating set
is dominating.

Orient the edges of the complete graph on $N\ge k$ vertices
independently and uniformly at random. A given $k$-set has no
common in-neighbor with probability $(1-2^{-k})^{N-k}$. Thus
Erd\H os \cite{E} obtained $f(k)\le N$ whenever
$\binom Nk(1-2^{-k})^{N-k}<1$. Together with the lower bound
of Szekeres and Szekeres \cite{SS}, this gives
\[
              (k+2)2^{k-1}-1\le f(k)\le(\ln 2+o(1))k^2 2^k .
\]
Barbour, Godbole and Qian \cite{BGQ} used Poisson approximation
to sharpen this sufficient condition on $N$.
For a version concerning families of tournaments, see Jeffries \cite{J}.

\begin{theorem}\label{main}
As $k\to\infty$, $f(k)=O(k^{3/2}2^k)$.
\end{theorem}

Equivalently, for all sufficiently large $n$, some $n$-vertex
tournament has domination number at least
\[
                \log_2 n-\tfrac32\log_2\log_2 n-O(1).
\]

We use $\log$ and $\ln$ for logarithms to bases two and $e$,
respectively, and write $a\asymp b$ if $a=O(b)$ and $b=O(a)$.
Unless specified otherwise we work over the field $\F$ of two elements.

\subsection*{Outline of the proof}
Call a $k$-set a \emph{target} and a common in-neighbor of the target
a \emph{witness}. For $2^k\le N\le k^2 2^k$ the union bound of
Erd\H os has $\binom Nk=2^{k^2+O(k\log k)}$ terms. We shall arrange
that many targets give rise to the same event in the union bound.

We first describe a simpler construction that gives the desired bound for a restricted family of targets. Take $m\le k$ with $2^m\mid N$ and
$N/2^m\ge 2k$. Partition the vertices into classes, each a copy
of $\F^m$, with labels $z_c$ spanning $\F^m$. Order the classes,
choose independent fair bits $\xi_{c\ell}$ for $c<\ell$ and put
$\xi_{\ell c}=1+\xi_{c\ell}$. Orient edges within classes
arbitrarily. For $c\ne\ell$ use the rule
\[
 (c,x)\ \text{beats}\ (\ell,y)
 \quad\Longleftrightarrow\quad x\cdot z_\ell+y\cdot z_c+\xi_{c\ell}=1 .
\]
Fix a target $T$ meeting $k$ distinct classes whose labels span
$\F^m$. Call a class disjoint from $T$ a \emph{candidate class}.
In such a class $c$ the witnesses are the solutions of $Rx=\beta$,
with row $z_\ell^{\mathsf T}$ and right side
$\beta_\ell=1+\xi_{c\ell}+y\cdot z_c$ for each $(\ell,y)\in T$.
For different $c$ the vectors $\beta$ use disjoint sets of fair
bits, so they are independent and uniform in $\F^k$. Since $R$
has rank $m$, each system has a solution with probability $2^{m-k}$.
Let $E_T$ be the event that no candidate class contains a witness. Then
\[
 \Pr(E_T)=(1-2^{m-k})^{N/2^m-k}\le\exp(-N/2^{k+1}),
\]
since $N/2^m-k\ge N/2^{m+1}$. The upper bound is independent of $m$.

How many distinct events $E_T$ are there? For each $m\times m$
matrix $D$ form $T_D$ by replacing each $(\ell,y)\in T$ by
$(\ell,y+Dz_\ell)$. In a candidate class $c$, the point $x$ is a
witness for $T$ precisely when $x+D^{\mathsf T}z_c$ is a witness
for $T_D$, since $(Dz_\ell)\cdot z_c=(D^{\mathsf T}z_c)\cdot z_\ell$.
Thus $E_{T_D}=E_T$. The target labels span $\F^m$, so for fixed
$T$ the $2^{m^2}$ translates $T_D$ are distinct.
Counting each event only once gives
\[
 \Pr\Big(\bigcup_T E_T\Big)
 \le \frac{N^k}{2^{m^2}}\exp(-N/2^{k+1}),
\]
where $T$ ranges over targets meeting $k$ distinct classes whose labels
span $\F^m$. For $m=k-\lceil\sqrt k\rceil$ and $N=\lceil Ck^{3/2}\rceil 2^k$,
we have $k\log N-m^2=(2+o(1))k^{3/2}$. Thus the bound is less than
one for large $C$, giving witnesses for all these targets simultaneously.

What goes wrong for an arbitrary target? Two points in one class
give the same row but may give different right sides. For $k$ distinct
classes with labels of rank $r<m$, the probability of a solution in
a candidate class drops to $2^{r-k}$. Auxiliary vertices serve as witnesses for
targets with many repeated classes or linear relations among the vectors
defining the labels. For the remaining targets we perturb the rows at
random to obtain full column rank in many candidate classes. How many
translations can we retain?

\smallskip
\noindent\textbf{A first bound by counting equations
(Sections~\ref{construction}--\ref{translations}).}
Suppose each ordered target has at least $2^{k^2-S}$ distinct
translates with the same failure event. Thus $S$ measures the loss
in dimension from $k^2$. For the targets treated above we could take $S=k^2-m^2$. For
$S\ge k\log k$ there are at most $N^k2^{-k^2+S}=2^{O(S)}$ distinct
events. If each has probability at most $\exp(-c_0N/2^k)$ for some
absolute $c_0>0$, it suffices to take $N$ a large constant multiple
of $S2^k$.

In the full construction we divide the classes into layers and
seek a witness in a layer depending on the target. For layer $i$
we allow a loss of $O(i^2S)$ dimensions and gain a factor $e^{i/16}$
in the exponent of the probability bound (Sections~\ref{witnesses}
and~\ref{translations}). We give the count for $i=1$.

Choose a depth $d$ and put $u=2^d$, $L=d+1$. Fix the auxiliary vertices
and shift the target points in each class by a common vector perpendicular
to its perturbations. This leaves $k^2-O(k^2/u)$ dimensions for the
shifts (Lemma~\ref{shifts}). To translate many candidate classes at once,
we let their matrices share columns.

Divide the layer into $O(k)$ bundles of classes, with $v=Lu$ bundles
at each leaf of complete binary trees of depth $d$. The $uv/2^a$
bundles below a node at depth $a$ form a group. Split each label
into blocks $0,\ldots,d$. At depth $a$ we add columns using blocks
$0,\ldots,a$ of the target labels. The unperturbed columns through
depth $a$ form a common matrix $R$ for the group. Its image has
codimension $O(k/2^a)$ in the groups we use.

We read the candidate labels in reverse order. Write $z$ for block
$b=d-a$ of a candidate label. It contributes $Yz$ to the change
in the right side, where $Y$ depends linearly on the target shifts.
To cancel this change by shifting the candidate point by $Xz$,
we seek one linear map $X$ per group satisfying
\[
                   RX=Y,\qquad w\cdot Xz=0
\]
whenever $z$ and the perturbation $w$ come from the same bundle.
Here $Xz$ uses only coordinates through depth $a$, so it is
perpendicular to all later perturbations. We add the shifts over
all blocks.

\smallskip
\noindent\emph{Solving $RX=Y$.}
The blocks $z$ in a group span $O(v)$ dimensions. On each basis
vector the value of $Y$ must lie in the image of $R$. Over all
groups at depth $a$ this gives at most a constant times
\[
                  \frac{k2^a}{uv}\cdot v\cdot\frac{k}{2^a}
                      =\frac{k^2}{u}
\]
conditions on the target shifts.

\smallskip
\noindent\emph{Keeping the perturbation terms unchanged.}
In one bundle the blocks $z$ span $O(2^b)$ dimensions. We allow
$O(L2^a)$ dimensions for the perturbations $w$ to discard only
an $O(1/L)$ fraction of bundles at each depth. Taking bases for
$w$ and $z$ gives $O(kL2^a2^b)=O(Lku)$ equations in the layer.
Each imposes at most one further condition on $Y=RX$ and hence
on the target shifts.

Increasing $u$ decreases the first bound and increases the second.
Summing over the $L$ blocks gives $S=O(Lk^2/u+L^2ku)$.
Taking $u\asymp\sqrt{k/\log k}$ gives
$f(k)=O(k^{3/2}(\log k)^{3/2}2^k)$ (Corollary~\ref{weaker}).

\smallskip
\noindent\textbf{Removing the logarithmic factor
(Sections~\ref{reduction}--\ref{leaves}).}
We now take $L=1$, so $v=u$, and choose $\eta_a\ge1$ with
$\sum_a\eta_a^{-2}=O(1)$. At depth $a$ we increase the label
dimension by a factor $\eta_a^2$ and decrease the codimension bound
by a factor $\eta_a^4$. Thus solving $RX=Y$ imposes
$O(k^2/(u\eta_a^2))$ conditions at depth $a$ and $O(k^2/u)$ in total.

The larger label spaces give more equations $w\cdot Xz=0$. We choose
the labels and perturbations together so that many of these equations
are linearly dependent. For example, let $z(t)=(1,t,\ldots,t^{m-1})$ and
$w(t)=(1,t,\ldots,t^{n-1})$ over a field. Although $X$ has $mn$
entries, the equations $w(t)^{\mathsf T}Xz(t)=0$ have rank at most
$m+n-1$ as $t$ varies, since the polynomial has degree at most $m+n-2$.

In each bundle we use consecutive powers of a field generator to
preserve the rank of the witness equations. By omitting certain exponents
in the labels (see Lemma~\ref{products}), we keep the total rank of
$w\cdot Xz=0$ in the first layer at $O(ku)$ even in binary coordinates.
Thus
\begin{equation}\label{balance}
             N=O\left(2^k\left(\frac{k^2}{u}+ku\right)\right).
\end{equation}
Balancing the terms gives $u\asymp\sqrt k$ and $N=O(k^{3/2}2^k)$.

\subsection*{Independent discovery and AI assistance}
In early November 2026, the author had the idea of using an
algebraic partial-completion approach to improve the classical
upper bound of Erd\H os. With the assistance of ChatGPT, this
approach yielded an asymptotic improvement and was further refined
over the following weeks, ultimately leading to the bound
$f(k)=O(k^{3/2}2^k)$. On December 29, 2026, while preparing the
present manuscript, the author learned of independent work by
Korsky (\href{https://hexagonmath.org/2612.10986v2}{hexagon:2612.10986v2}),
who obtains $f(k)=O(k^{5/3}2^k)$ using a related algebraic approach.

\section{The random tournament}\label{construction}
Write $\E$ for expectation and $\ind_E$ for the indicator of an
event $E$. Subscripts on $O$ indicate dependence of the implicit
constant. We give both constructions together, taking $L=d+1$ for
Corollary~\ref{weaker} and $L=1$ for Theorem~\ref{main}, where $d$
is the depth of the trees. For sufficiently large $k$ take $u=2^d$ and put
\begin{equation}\label{budget}
     v=Lu,\qquad S=L\frac{k^2}{u}+L^2ku,\qquad
                  k^{1/3}\le u,\quad L_0uv\le k ,
\end{equation}
where $L_0$ is a large absolute constant. We will use $O(S2^k)$ vertices.
For $0\le a\le d$ put $x_a=2^a$, $y_a=2^{d-a}$ and $q_a=x_a\eta_a^4$.
For the first bound take $\eta_a=1$. In general we allow any $\eta_a\ge1$
satisfying
\begin{equation}\label{profile}
 \eta_0=\eta_d=1,\qquad \eta_a=\eta_{d-a},\qquad
 1/1.01\le\eta_{a+1}/\eta_a\le1.01,\qquad
                   \sum_{a=0}^d\eta_a^{-2}\le1000L .
\end{equation}
The last inequality lets us sum the numbers of conditions and the
fractions of bundles discarded. For later use note that
$q_a$ increases from $1$ to $u$ and
\begin{equation}\label{scales}
 \sum_{c=0}^a x_c\eta_c^j=O(x_a\eta_a^j)\quad(0\le j\le12),
 \qquad Lx_a^2\eta_a^{14}\le Lu^2\le k .
\end{equation}
The first bound follows by summing a geometric series and the
second from $\eta_a\le1.01^{d-a}$.

\subsection*{Layers and groups}
The tournament has main and auxiliary vertices. Divide the main
vertices into layers $1,\ldots,u$. In each layer take
$A=\lceil A_0k/(uv)\rceil$ complete binary trees of depth $d$ with
$v$ bundles at each leaf. Here $A_0\ge1$ is a large constant, so the
number $B=Auv$ of bundles per layer lies between $A_0k$ and $2A_0k$.
A node at depth $a$ determines a group of $N_a=v y_a$ bundles
below it. Write $g_a(p)$ for the group containing bundle $p$.
Give all bundles and groups distinct indices across layers and trees.
Order the bundles in each tree from left to right, fixing an arbitrary
order within each leaf.

Each bundle consists of classes. In layer $i$ let $E_{i,a}$ be the
space on the first $m_{i,a}=\max\{0,\lfloor k-Kik/q_a\rfloor\}$
coordinates of $\F^k$.
Here $K\ge1$ will be chosen in Section~\ref{ranks}. Write $I_{i,a}$
for the coordinate space added at depth $a$, so that
$E_{i,a}=E_{i,a-1}\oplus I_{i,a}$ with $E_{i,-1}=0$. Put
$E_i=E_{i,d}$ and $m_i=m_{i,d}$. Each class in layer $i$ is a copy
of $E_i$, hence a singleton if $m_i=0$. For a class $c$ let $j(c)$
and $p(c)$ be its layer and bundle, respectively.

Give a vertex of layer $j$ weight $j$ and an auxiliary vertex weight
$u$. For a target of average weight $\mu$ we seek a main witness in layer
\begin{equation}\label{layer}
                          i=\lceil\mu/2\rceil .
\end{equation}
If the target contains $r$ auxiliary vertices, then $ur\le2ik$.
All points of a class make the same comparison with an auxiliary
vertex. This leaves at most $k-r$ equations on a candidate point,
so we use smaller classes when $r$ is large. Targets of larger
average weight admit fewer translations. We compensate by favoring
lower layers against higher ones. Section~\ref{witnesses} shows
that the gain is exponential in $i$.

\subsection*{Sources}
We obtain the label of each class from a vector
$\omega=(\omega_0,\ldots,\omega_d)$ called its \emph{source}.
Each block $\omega_b$ consists of shorter vectors called \emph{tags}.
One random choice can determine how an auxiliary vertex compares
with all classes in a bundle sharing a nonzero tag value. This
will let us control linear relations among the blocks.

For each $b$ let $D_b^*$ be the least power of two at least
$16\log(2q_b)$. Use a tag $\nu=(b,D)$ for every power of two
$2\le D\le D_b^*$. The tag indexed by $D$ will detect repetitions
when at most $D$ positions in a bundle occur in relations.
Give this tag weight
\[
               w_\nu=\left\lceil W(q_b/D^2+\log(2q_b))\right\rceil ,
\]
where $W$ is a sufficiently large absolute constant. In layer $i$
put $\kappa=iw_\nu$ for this tag. Its values are zero and the entries
of a list of $2^{16\kappa}$ vectors in $Y_{i,\nu}=\F^{64D\kappa}$. We also
use a table of zeros and ones with these list positions as columns
and $2^{8\kappa(D_b^*+1)}$ rows. A one means that the auxiliary vertex wins.
We need many rows winning on prescribed columns when we use an
auxiliary witness, and many columns with zeros in prescribed
rows when we use a main witness.

\begin{samepage}
\begin{lemma}\label{tables}
For each layer and tag we can choose the list and table with the
following properties.
\begin{enumerate}
\item The entries at any $D$ or fewer distinct positions are linearly
independent. In particular all entries are nonzero and distinct.
\item On any $l\le 4w_\nu(D_b^*+1)$ distinct columns, a proportion
at least $(1-2^{-\kappa})2^{-l}$ of the rows have ones in all
these columns.
\item Given an affine subspace of $Y_{i,\nu}$ of codimension $a\le2\kappa$
and $c\le \kappa/16$ distinct rows, a proportion at least
$(1-2^{-\kappa})2^{-a-c}$ of the list entries belong to the subspace
and have zeros in these rows.
\end{enumerate}
\end{lemma}
\end{samepage}
\begin{proof}
Choose the vectors independently and uniformly and the table entries
by independent fair coins. The probability of a nonempty zero sum
of at most $D$ positions is at most $D2^{-48D\kappa}$. The counts
in the other two assertions are binomial with means at least
$2^{4\kappa}$ and $2^{13\kappa}$, respectively. For a binomial variable $X$
of mean $m$, Markov's inequality applied to $e^{-\delta X}$ gives
$\Pr(X\le(1-\delta)m)\le\exp(m(\delta(1-\delta)+e^{-\delta}-1))
\le e^{-m\delta^2/2}$ for $0<\delta<1$. Take $\delta=2^{-\kappa}$.
Since $D_b^*=O(\kappa)$ the logarithm of the number of choices
of rows, columns and affine equations is polynomial in $\kappa$.
Thus the sum of the failure probabilities is less than one for
large $W$.
\end{proof}

Put $Y_{i,b}=\bigoplus_D Y_{i,(b,D)}$ and $Y_i=\bigoplus_b Y_{i,b}$.
Since $\sum_D 1/D\le1$ and $\sum_D D<2D_b^*$,
\begin{equation}\label{sourcewidth}
 \sum_D D w_{(b,D)}=O_W(q_b+\log^2(2q_b))=O_W(q_b),
 \qquad \dim Y_{i,b}=O_W(iq_b).
\end{equation}
Define a distribution $\pi_i$ on sources in layer $i$ as follows. Choose
$t$ among the distinct values in
$\{0\}\cup\{w_\nu\}$ with probability proportional to $2^{-t}$.
Set all tags with $w_\nu\le t$ to zero and choose the remaining
tags independently and uniformly from their lists. The option of
setting tags to zero will allow us to solve homogeneous equations
on the source in Lemma~\ref{supply}.

For each source $\omega$ of positive mass take
\begin{equation}\label{size}
 \lfloor M_i\pi_i(\omega)\rfloor\quad\text{classes in each bundle},\qquad
 M_i=\frac{CS\,e^{-i/16}2^{k-m_i}}{B}.
\end{equation}
The constant $C$ is chosen last. By \eqref{scales} and
\eqref{sourcewidth} every positive mass is at least $2^{-C_*iu}$ for a constant
$C_*$ depending only on $W$. Indeed, the negative logarithm of each such
mass is at most
$1+\max_\nu w_\nu+16i\sum_\nu w_\nu$. Fix $L_0>C_*+2$.
Since $k-m_i\ge ik/u\ge L_0iu$, even after omitting any $k$ classes
we have at least $(1-o(1))M_i\pi_i(\omega)$ copies of each such source,
uniformly in $i$ and $\omega$.

\subsection*{Labels}
For block $b$ put $a=d-b$. Each group at depth $a$ has a
separate label space. For the sharper bound we allow a second
image of this block at a smaller depth $e_b$. Let
\[
       \mathcal D_b=\{a,e_b\},\qquad
       0\le e_b\le a,\qquad a-e_b\le b .
\]
For the first bound take $e_b=a$, so there is just one depth. We require
that each depth occur in at most ten of the sets $\mathcal D_b$.

For $e\in\mathcal D_b$ and a group $f$ at depth $e$ in layer $i$,
take a separate space $Z_{b,e,f}$ of dimension $\lceil P i v\eta_e^2\rceil$,
where $P$ is a large constant. For each bundle $p$ of $f$ take
a linear map
\[
                    P_{p,b,e}:Y_{i,b}\longrightarrow Z_{b,e,f}.
\]
The label $z_c$ of class $c$ in $p$ with source $\omega$ lies
in the direct sum of these spaces over all blocks, depths, groups
and layers. For each $b,e$ put $z_{c,b,e}=P_{p,b,e}\omega_b$
in $Z_{b,e,g_e(p)}$ and zero in the other groups.
The prefix $z_c^{\le a}$ keeps all images of blocks $b\le a$.

\subsection*{Main edges}
For every group $g$ at depth $a$ in layer $i$ choose independently
a uniform linear map $A_g$ from the entire space of prefixes through
$a$ to $I_{i,a}$. For a class $c$ write
\[
                     A[c]z=\sum_{a=0}^d A_{g_a(p(c))}z^{\le a}.
\]
For each bundle $p$ in layer $i$ take spaces $V_{p,a}\le I_{i,a}$
and put $V_p=\bigoplus_a V_{p,a}$. We choose these spaces and
the label maps in Section~\ref{ranks}.

Order the classes by layer, breaking ties arbitrarily. Make the following
choices independently for each unordered pair of classes. For $c<\ell$ in layers
$i\le j$, with probability $(j-i)/(8k)$ direct all edges from $c$ to $\ell$.
Otherwise $(c,x)$ beats $(\ell,x')$ precisely when
\begin{equation}\label{edge}
 \xi_{c\ell}+x\cdot(A[c]z_\ell+e_{c\ell})
             +x'\cdot(A[\ell]z_c+e_{\ell c})=1 .
\end{equation}
Here $\xi_{c\ell}$ is a fair bit and $e_{c\ell},e_{\ell c}$ are
uniform in $V_{p(c)},V_{p(\ell)}$, respectively. Call pairs directed by the
first
rule \emph{automatically directed}. Sample the bit and
both perturbations independently of one another and of the first rule, even
for automatically directed pairs.
Orient edges within classes arbitrarily.

\section{The two uses of auxiliary vertices}\label{auxiliary}
We first use auxiliary vertices as witnesses for targets with many
repetitions or relations. We then use the same comparisons in
reverse when an auxiliary vertex belongs to the target.

\subsection*{Repetitions and relations}
In an ordered target call the positions of main vertices
\emph{main positions}. Write $r$ for the number of auxiliary
vertices, $s=k-r$, $\C$ for the set of occupied main classes and
$\Delta=s-|\C|$. In bundle $p$ mark a
main position at block $b$ if it occurs in a nonempty zero sum
of the source blocks $\omega_b$ in $p$. Write $\sigma_{p,b}$ for
the number of such positions. At block
$b>0$ the \emph{eligible} positions are those marked at $b-1$. Indeed, only
these
positions can occur in a relation whose source blocks sum to zero in each
bundle at
$b-1$. All main positions are eligible at block zero.

Fix large positive integers $M,M_*$. We need a local bound on
the number of eligible positions. For block $b$ partition every
group at depth $a=d-b$ into $L$ sets of $u y_a$ bundles. Let
$\mathcal F_b$ consist of these sets. For $b>0$ we may add other
sets of bundles, each in a single layer, subject to
\begin{equation}\label{families}
       |\mathcal F_b|\le e^{2u},\qquad
       |F|\le 4(M+2)u q_{b-1}\quad(F\in\mathcal F_b).
\end{equation}
There are only polynomially many original sets. For $b>0$ their
size satisfies $u y_a=u2^b\le 2u q_{b-1}$, and for $b=0$ each
has size $u$. The original sets suffice for Corollary~\ref{weaker}.

Call a target \emph{regular} if $\Delta\le Mu$ and, for each block $b$,
\begin{enumerate}
\item each $F\in\mathcal F_b$ contains at most $Mu$ eligible
positions,
\item $\sum_p\sigma_{p,b}\le M_* k/q_b$, summing over all layers.
\end{enumerate}
In particular, a group at depth $d-b$ has at most $MLu=Mv$
eligible positions. The local bound controls the number of
vectors mapped to a common space at depth $d-b$. The global bound controls
the total loss of rank in these maps.

\subsection*{Comparisons}
Take $k2^k$ auxiliary vertices of each type specified below. Orient the
edges among
them independently and uniformly. Choose the comparisons below independently of
these orientations and of the main edges. An auxiliary vertex either beats
or loses
to an entire main class.
By default the class wins with probability $\rho=\tfrac12 e^{u/(4k)}$.
We allow two exceptions, each with a \emph{charge} measuring
the loss in the probability of finding a main witness in the bundle.
\begin{itemize}
\item In an ordinary exception each class wins with probability
$1/4$. The charge is one.
\item In an exception for tag $\nu$ the charge is $1/w_\nu$.
Toss a fair coin for the bundle. On one outcome each class wins
with probability $(1-1/(2w_\nu))/2$. On the other choose a
uniform row of the table of Lemma~\ref{tables}. A class with a
nonzero tag wins if its entry in that row is zero. Each class
with zero tag wins with probability $1/4$.
\end{itemize}
Once the exceptions are fixed, make independent choices in
different bundles. In each bundle use independent coins for the
classes except where a table row decides the comparisons. We
call the two outcomes of the bundle coin the independent outcome
and the table outcome.

A \emph{test of block $b$} on a set of at most $C_1 u q_b$ bundles
in a layer is made as follows, where $C_1=4(M+2)$. Independently
in each of these bundles choose an ordinary exception with
probability $1/(4q_b)$, an exception for $(b,D)$ with probability
$D^{-4}$ for each $D$, and the default otherwise. Condition these
choices on the sum of the charges being at most $C_0u$, for a large
constant $C_0$ depending only on $M,W$. Before conditioning the mean
total charge is at most
$C_1u q_b(1/(4q_b)+\sum_D D^{-4}/w_{(b,D)})=O(C_1u)$.
Prescribing the choices in at most $Mu+1$ bundles adds at most
$Mu+1$ to this bound. By Markov's inequality we may choose $C_0$
so that the condition still holds with probability at least $1/2$.
Thus conditioning reduces the probability of any such prescription
by at most a factor of two.

Use the following types, making the choices independently for
each auxiliary vertex. Outside the chosen sets use the default.
\begin{enumerate}
\item One type uses only the default.
\item For each $b$ a local type chooses a uniform $F\in\mathcal F_b$.
At $b=0$ make ordinary exceptions throughout $F$. For $b>0$
test block $b-1$ on $F$, since its marks are the eligible
positions at $b$.
\item For each $b$ a global type partitions each layer into
$\lceil B/\lceil u q_b\rceil\rceil$ fixed sets of size at most
$\lceil u q_b\rceil$. Independently in each layer choose a
uniform set of the partition and test block $b$ on it.
\end{enumerate}
Every auxiliary vertex has total charge at most $C_0u$ in each
layer. There are $O(d+1)$ types. Thus by \eqref{size} the order is
\begin{equation}\label{order}
              N\le CS2^k\sum_{i\ge1}e^{-i/16}
                      +O(k(d+1)2^k)=O(CS2^k).
\end{equation}

\begin{lemma}\label{aux}
With probability $1-o(1)$ every nonregular target has an auxiliary
witness.
\end{lemma}
\begin{proof}
Fix a target. Compare the success probability of an auxiliary
vertex outside it with
\[
                   (1-\rho)^k=2^{-k}\exp(-u/4+O(1)).
\]
We call the ratio the \emph{gain}. The auxiliary vertex wins
with probability $1-\rho$ per distinct class under the default
rule and $1/2$ per auxiliary vertex. Since $1-\rho<1/2$, for
exceptions we may bound the gain from below by comparing the
success probability on $n$ positions in a bundle with $2^{-n}$.

\smallskip
\noindent\emph{The gain from a block test.}
In a tag exception for $\nu=(b,D)$ let $l$ be the number of distinct nonzero
tags
among these $n$ positions and $z$ the number of zero tags, counted
with multiplicity. The independent outcome gains at
least $(1+1/(2w_\nu))^n$. If $l\le4w_\nu(D_b^*+1)$, the table outcome
gains at least
\[
                    (1-2^{-iw_\nu})(3/2)^z 2^{n-z-l}
\]
in layer $i$, by Lemma~\ref{tables}. The average is at least one
for $n\ge1$ since $2^{-iw_\nu}\le1/(2w_\nu)$. If $l$ is larger,
the independent outcome alone, including its probability $1/2$,
gains at least $\tfrac12\exp(n/(3w_\nu))>1$. An empty bundle
has gain one.

Suppose $\sigma=\sigma_{p,b}>0$. We specify a preferred exception
in $p$. If $\sigma>D_b^*$, choose the ordinary exception, which
gains at least $(3/2)^n$. Otherwise choose the tag exception for
the least allowed $D\ge\sigma$. Every relation among the
blocks uses at most $D$ positions. By Lemma~\ref{tables} each
nonzero $(b,D)$-tag in the relation occurs an even number of
times. Hence each marked position has a zero or repeated tag.
A nonzero tag of multiplicity $m\ge2$ contributes $m-1\ge m/2$ to $n-l$,
so $n-l\ge\sigma/2$. In the
range of the table estimate the average gain is at least
$\tfrac12(1+(1-2^{-iw_\nu})(3/2)^{\sigma/2}) \ge
(1-2^{-W})^{1/2}(3/2)^{\sigma/4}$.
Outside this range the independent outcome alone contributes at least
$\tfrac12\exp(4(D_b^*+1)/3)$. Since $1\le\sigma\le D_b^*$, the average gain
is at
least $e^{c\sigma}$ in both cases for some absolute $c>0$ and large $W$.

Designate at most $Mu+1$ bundles with marks in the set being
tested. Let $I_p$ indicate the preferred exception in such a
bundle $p$, with probability $\lambda_p$ before conditioning
and gain $\gamma_p$. For any subset $J$ of these bundles,
$\E\prod_{p\in J}I_p\ge\frac12\prod_{p\in J}\lambda_p$ after conditioning.
Given the exceptions, the comparisons are independent across bundles.
All nonpreferred choices have gain
at least one. Expanding over the designated bundles and using $1/2\ge
2^{-|J|}$ for
$J\ne\varnothing$, we obtain a gain of at least
\begin{equation}\label{blockgain}
 \E\prod_p(1+(\gamma_p-1)I_p)
 \ge\prod_p\big(1+\tfrac12\lambda_p(\gamma_p-1)\big)
 \ge\exp\left(c'\sum_p\sigma_{p,b}\right)
\end{equation}
for an absolute $c'>0$. Indeed, writing $\sigma=\sigma_{p,b}$,
for a tag exception $\lambda_p=D^{-4}\ge(2\sigma)^{-4}$ and
$\gamma_p\ge e^{c\sigma}$. For an ordinary exception
$\lambda_p=1/(4q_b)\ge2^{-\sigma/16}/2$ and
$\gamma_p\ge(3/2)^\sigma$. In both cases the logarithm of the
factor grows at least linearly in $\sigma$ and is positive for
every $\sigma\ge1$.

\smallskip
\noindent\emph{Applying the tests.}
For $\Delta>Mu$ the default type gains at least $2^\Delta$.
If a local bound fails, the offending set is selected with
probability at least $e^{-2u}$. At $b=0$ the ordinary exceptions
then gain at least $(3/2)^{Mu}$. For $b>0$ designate bundles with
marks at $b-1$ until their total first exceeds $Mu$. This takes at
most $Mu+1$ bundles, so \eqref{blockgain} gives a gain of at least
$e^{c'Mu}$ conditional on the selection.

For the global bound there are at most $4A_0 k/(u q_b)$ sets
per layer. If any set contains more than $Mu$ marks, the same
argument applies. Otherwise designate every bundle with marks
in each selected set. By independence between layers the gains
in \eqref{blockgain} multiply. If the global bound fails, the
expected number of selected marks is at least
$(u q_b/(4A_0k))\sum_p\sigma_{p,b}>M_*u/(4A_0)$.
Convexity of the exponential gives a gain of at least
$\exp(c'M_*u/(4A_0))$.

Choose $M$ with $c'M>3$ and $M\ge10$, and $M_*$ sufficiently large
after $A_0$. In every case some type gains at least $e^{u/2}$ for
large $k$. The trials of its at least $k2^k-k$ vertices outside
the target are independent. The probability of no success is at
most $\exp(-k e^{u/5})$ for large $k$. Summing over at most $N^k$
targets proves the lemma.
\end{proof}

\subsection*{Using the comparisons in reverse}
Expose the selections, the choices of exceptions, the bundle coins
and the table rows. Leave all individual class coins unexposed,
including those for zero tags. In a fixed bundle $p$ let $\Lambda_p$
be the sum of the charges of the $r$ auxiliary vertices of the
target. Write $\beta_p(\omega)$ for the conditional probability that
a class of source $\omega$ in this bundle beats them all. The extra
variable $e$ in the next lemma will stand for the perturbations
in the equations coming from repeated classes.

\begin{lemma}\label{supply}
Suppose $p$ is in layer $i$ and $\Lambda_p\le i/16$. Let $Q(\omega,e)=0$
be a homogeneous linear system of rank $\lambda$ on $Y_i$ and an additional
binary vector space. If $\omega$ has law $\pi_i$ and $e$ is independently
uniform on the latter space, then for a constant $C_2$ depending
only on $W$,
\[
 \E_{\omega,e}\big[\ind_{\{Q(\omega,e)=0\}}\beta_p(\omega)\big]
             \ge\tfrac14\,2^{-\lambda}\rho^r e^{-C_2\Lambda_p}.
\]
\end{lemma}
\begin{proof}
In the product $\rho^r$ replace $\rho$ by $1/4$ for each ordinary
exception and by $1/2$ for each tag exception, including the
factor $1-1/(2w_\nu)$ on the independent outcome. The resulting product
is at least $\rho^r e^{-C_2\Lambda_p}$, since $w_\nu=O_W(u)$
and $\ln(2\rho)=u/(4k)=O_W(1/w_\nu)$. It remains to account for
the table outcomes relative to $1/2$. Let $c_\nu$ count these
comparisons for tag $\nu$, so $\sum_\nu c_\nu/w_\nu\le i/16$.

Order the tags by increasing weight, breaking ties arbitrarily,
and put $e$ last. Let $\lambda_\nu$ be the drop in rank of $Q$ on
the remaining variables when tag $\nu$ is removed, and $\lambda_e$
the last drop. These sum to $\lambda$. Given earlier choices extending to a
solution in the ambient spaces, the current tag must satisfy exactly
$\lambda_\nu$ independent affine equations to retain an extension. Indeed,
modulo the image of the later variables the current tag map has rank
$\lambda_\nu$.

Take $t$ to be the largest weight $w_\nu$ with $\lambda_\nu>2iw_\nu$,
or zero if there is none. The cutoff $t$ has probability at least
$2^{-t-1}$ since $\sum_{j\ge0}2^{-j}=2$. Setting all tags with $w_\nu\le
t$ to zero leaves the
system soluble by homogeneity. Each table comparison there costs
a further factor $1/2$, since a zero tag wins with probability
$1/4$. For a remaining tag, Lemma~\ref{tables}(3) gives probability
at least $(1-2^{-iw_\nu})2^{-\lambda_\nu-c_\nu}$ of retaining a completion
and winning all its table comparisons. Indeed $c_\nu\le iw_\nu/16$
and repeated rows need only be counted once. Apply this estimate
successively. The product of the factors
$1-2^{-iw_\nu}$ is at least $1/2$ for large $W$, since
$\sum_\nu 2^{-w_\nu}\le\sum_b D_b^*(2q_b)^{-W}$ is uniformly small.

The last variable contributes $2^{-\lambda_e}$. Relative to $2^{-\lambda}$
and the initial product we have obtained at least
\[
                   \tfrac14\,2^{-t+\sum_{w_\nu\le t}(\lambda_\nu-c_\nu)} .
\]
If $t>0$ the sum of the $\lambda_\nu$ in this exponent exceeds $2it$
and that of the $c_\nu$ is at most $it/16$. This proves the result.
\end{proof}

\section{Ranks along the tree}\label{ranks}
We first choose the labels, then the common matrices and finally
the perturbations. We allow restrictions on the random choices
that will be needed in Section~\ref{reduction}.

\subsection*{Choosing the labels}
Fix block $b$, a layer $i$ and a group $f$ at depth $e_b$. For
each eligible position of a regular target in $f$ take the pair
$(p,\omega_b)$ consisting of its bundle and source block. Regard
the vectors from distinct bundles as lying in separate copies of
$Y_{i,b}$. At each depth in $\mathcal D_b$ the maps of the bundles
add their images in each common space. By the \emph{loss of rank}
on a list we mean the dimension of the kernel on its span.

Let $\mathcal K(\mathcal L)$ be the span of a list $\mathcal L$
as above. If $e_b<d-b$, first choose the maps at $d-b$ and
replace $\mathcal K(\mathcal L)$ by its intersection with their
kernel. Before choosing the maps at $e_b$ we require
\begin{equation}\label{prelim}
       \dim\mathcal K(\mathcal L)\le 4Mv
                         \qquad\text{for every such list }\mathcal L.
\end{equation}
When $e_b=d-b$ there is no earlier map and the list itself
has length at most $Mv$ by regularity.

\begin{lemma}\label{prefixlemma}
Under \eqref{prelim}, for sufficiently large $P$ the maps at
$e_b$ can be chosen for all $b$ so that for every regular target
and every $a$,
\begin{equation}\label{prefix}
       \rk\{z_\ell^{\le a}:\ell\in\C\}\ge s-C_3 k/q_a ,
\end{equation}
where $C_3$ is independent of $K,P$.
\end{lemma}
\begin{proof}
Choose independent uniform maps from the source copies into
$Z=Z_{b,e_b,f}$. Their sum restricts to a uniform map on
$\mathcal K(\mathcal L)$. For each list of length $n$ we bound the loss
after all maps of this block by
\begin{equation}\label{loss}
                         \frac{n q_b}{v\eta_{e_b}^2}.
\end{equation}
The empty list has loss zero. For $n>0$ let $w$ be the least integer
exceeding \eqref{loss}. A loss of at least $w$ requires the map to
annihilate $w$ independent vectors of $\mathcal K(\mathcal L)$. By
\eqref{prelim} there are at most
$2^{4Mvw}$ ordered choices, each having probability $2^{-w\dim Z}$. For
$P\ge8M$ the
failure probability is at most
$2^{-(P/2)i\max\{v,nq_b\}}$.

The bundle multiplicities can be specified in
$\log\binom{v2^{d-e_b}+n}{n}=O(v+nq_b)$ bits since
$d-e_b\le2b$ and $n\log(1+v/n)=O(v)$. The entries require
$O(inq_b)$ more bits by \eqref{sourcewidth}. Thus for large $P$
we can sum over all unordered lists and lengths in $f$, choosing
the maps separately in each group.

Consider the relations on the $s$ main label prefixes through block
$a$, keeping repetitions. At step $b=0,\ldots,a$ send each remaining
relation to the tuple of sums of $\omega_b$, one per bundle. The maps
of block $b$ annihilate these tuples. In each group at depth $e_b$
their restrictions thus span at most \eqref{loss} dimensions for the
list of eligible positions there. Pass to the kernel of the map taking
bundle sums. Its relations use only positions marked at $b$, precisely
those eligible at the next step.

At block zero there are at most $k$ entries in total. At every later
step there are at most $M_* k/q_{b-1}=O(M_* k/q_b)$ entries.
By \eqref{loss} the sum of the image dimensions over these steps
is at most
\[
            O\left(\frac{M_* k}{v}
                     \sum_{b=0}^a\eta_{e_b}^{-2}\right)
                =O(M_* kL/v)=O(M_* k/u),
\]
by \eqref{profile} and the bounded multiplicity of the depths.
The final kernel is supported on at most $M_*k/q_a$ positions.
Rank-nullity gives \eqref{prefix} since $q_a\le u$ and removing
repeated classes does not change the span.
\end{proof}

\subsection*{Choosing the matrices and the perturbations}
Take $K>C_3+10$. Fix a regular target and let $i$ be given by
\eqref{layer}. Since $r\le2ik/u$ and $q_a\le u$, whenever
$m_{i,a}>0$ we have
\begin{equation}\label{gap}
         \rk\{z_\ell^{\le a}:\ell\in\C\}\ge m_{i,a}+4ik/q_a .
\end{equation}
For a group $g$ in layer $i$ at depth $a$ write $g_c$ for its
ancestor at depth $c$, including $g_a=g$. Define
\[
 R_g:E_{i,a}\longrightarrow\F^{\C},\qquad
 (R_g x)_\ell=x\cdot\sum_{c=0}^a A_{g_c}z_\ell^{\le c}.
\]
This map extends the map of its parent. We want its image to
have small codimension. At the leaves we also want injectivity
after deleting a few rows and adding the perturbations.

For constants $\varepsilon>0$ small and $H$ large put
\[
     \epsilon_a=\frac{\varepsilon}{L\eta_a^2},\qquad
     t_a=\lceil H L x_a\eta_a^{10}\rceil .
\]
By \eqref{profile} we may take $\sum_a\epsilon_a\le1/32$.
Suppose for each $p,a$ we are given a space
$\widetilde V_{p,a}\le I_{i,a}$ from which to choose the
perturbations. We require, for each group $g$ at depth $a$ and
each subspace $U\le I_{i,a}$ of dimension at most $t_a$, that
\begin{equation}\label{avoid}
  \#\{p\in g:U\cap\widetilde V_{p,a}^{\perp}\ne\{0\}\}
                                      \le\epsilon_a N_a .
\end{equation}
Perpendicular spaces here are taken in $I_{i,a}$ with its usual
dot product. For the first bound we take $\widetilde V_{p,a}=I_{i,a}$,
so the left side is zero.

\begin{samepage}
\begin{lemma}\label{paths}
For sufficiently large $H$, given \eqref{avoid}, we can choose the maps
$A_g$ and
subspaces $V_{p,a}\le\widetilde V_{p,a}$ with
\begin{equation}\label{width}
                  \dim V_{p,a}=O(i L x_a\eta_a^{12})
\end{equation}
so that for every regular target,
with $i$ as in \eqref{layer}, at least $7B/8$ bundles $p$ of layer $i$
satisfy both
of the following.
\begin{enumerate}
\item At each ancestor $g$ of depth $a$,
$|\C|-\rk R_g=O(ik/q_a)$.
\item At the leaf $g$ of $p$, every nonzero $x\in E_i\cap V_p^\perp$
satisfies $\wt(R_gx)>i\lceil\log k\rceil$, where $\wt$ is the
number of nonzero coordinates.
\end{enumerate}
\end{lemma}
\end{samepage}
\begin{proof}
Put $l=\lceil\log k\rceil$. At depth $a$ record the bundle and
source prefix through block $a$ of one representative per occupied
class. The row order is immaterial. Since the representatives have
total weight at most $2ik$, the number of multisets of bundles
is at most $2^{2ik}\prod_{j=1}^u(1-2^{-j})^{-B}=2^{O_{A_0}(ik)}$,
by assigning weight $2^{-j}$ per occurrence in layer $j$.
Each occurrence requires $O(jq_a)$ more bits by \eqref{sourcewidth}
and \eqref{scales}. Thus the number of lists is at most
\begin{equation}\label{lists}
                           2^{C_4ikq_a}
\end{equation}
with $C_4$ independent of $K,H,P$.

Expose the $A_g$ in increasing order of depth. For a fixed list
arising from a regular target, let $U_g$ be the span of the
projections on $I_{i,a}$ of those $x\in E_{i,a}$ with
$\wt(R_g x)\le il$. Put $D=\dim I_{i,a}$. For $D>0$ the $D$ new columns
are independent and uniform in the space of evaluations of linear
forms on the prefixes. Its dimension is the rank of the prefixes.
It contains the image of the parent, of dimension at most $m_{i,a}-D$.
By \eqref{gap} the quotient by that image therefore
has dimension at least $D+4ik/q_a$.

If $\dim U_g>t_a$, some $t_a$ independent vectors in $I_{i,a}$ have
quotient images admitting representatives of weight at most $il$. Conditional on
earlier depths, any fixed independent $t_a$-tuple has independent uniform
images in
the quotient. A union bound gives
\[
 \Pr(\dim U_g>t_a)\le
    2^{D t_a}\big((k+1)^{il}2^{-D-4ik/q_a}\big)^{t_a}
                 \le 2^{-2ikt_a/q_a},
\]
since $il\log(k+1)=o(ik/q_a)$. The bound also holds for $D=0$.

The $A x_a$ groups at depth $a$ give conditionally independent
trials. The probability that more than a fraction $\epsilon_a$
have $\dim U_g>t_a$ is at most
\[
                    2^{A x_a-2\epsilon_a A x_a ikt_a/q_a}.
\]
Since $\epsilon_a x_a t_a/q_a\ge\varepsilon H q_a$, we can take
$H$ large enough to sum over \eqref{lists}, all layers and all
depths. Fix such maps. For each target discard the bundles in
these exceptional groups. In each remaining group discard those
with $U_g\cap\widetilde V_{p,a}^{\perp}\ne\{0\}$, at most a
fraction $\epsilon_a$ by \eqref{avoid}.

Independently for each bundle take $V_{p,a}$ to be the span
of $w=\lceil C_5 i L x_a\eta_a^{12}\rceil$ independent uniform
vectors of $\widetilde V_{p,a}$. In a remaining bundle each
nonzero vector of $U_g$ has a fair dot product with each sample.
Thus $\Pr(U_g\cap V_{p,a}^\perp\ne\{0\})\le2^{t_a-w}$.
The probability of more than $\epsilon_a B$ such failures is at most
$2^{B-\epsilon_a B(w-t_a)}$. As
$\epsilon_a(w-t_a)\ge(\varepsilon C_5/2)i q_a$ for large $C_5$,
we can again sum over \eqref{lists}, layers and depths. Discard
these failures as well. The total fraction discarded is at most
$3\sum_a\epsilon_a<1/8$.

Along a remaining path the kernel increases by at most $t_a$ at
depth $a$, since its projection on the new coordinates lies
in $U_g$ and the kernel of this projection is the old kernel.
Thus its dimension through depth $a$ is
$O(Lx_a\eta_a^{10})=O(k/q_a)$ by \eqref{scales}. This proves the first
assertion since
$k-m_{i,a}=O(ik/q_a)$. If the second failed, take the last depth
$a$ with a nonzero component of $x$. The image of $x$ was already
determined there, so this component belongs to both $U_{g_a(p)}$
and $V_{p,a}^\perp$, a contradiction.
\end{proof}

\section{Counting witnesses}\label{witnesses}
Fix the maps and perturbation spaces as above and expose the
auxiliary choices as in Lemma~\ref{supply}. We do not condition
on the event of Lemma~\ref{aux}. The main class pairs and the
individual auxiliary class coins are still unexposed.

For a regular target take $i$ as in \eqref{layer}. In layer $i$
we have $\sum_p\Lambda_p\le C_0ur$. Retain all bundles satisfying
Lemma~\ref{paths} and
\begin{equation}\label{load}
                         \Lambda_p\le \theta ur/k ,
\end{equation}
where $\theta>0$ satisfies $2\theta\le1/16$ and $C_2\theta\le1/8$. Thus
$\Lambda_p\le i/16$. If $r>0$ at most $C_0 k/\theta$ bundles
violate \eqref{load}, and if $r=0$ none do. Take $A_0$ large enough
in terms of $C_0,\theta$ that at least $B/2$ bundles remain.
Use all unoccupied classes in these bundles as candidates.

\begin{lemma}\label{miss}
For some absolute $c>0$ independent of $C$, the conditional
probability that no candidate class contains a witness is at most
\[
                           \exp(-cCS\,e^{i/16}).
\]
\end{lemma}
\begin{proof}
In each occupied class $\ell$ choose one representative and let
$D_\ell$ be the span of the differences of its target points.
For a candidate class $c'$ in bundle $p$ require
\begin{equation}\label{agree}
                 A[\ell]z_{c'}+e_{\ell c'}\perp D_\ell
                                     \qquad(\ell\in\C),
\end{equation}
even on automatically directed pairs. Then beating the representatives
suffices to beat all main vertices of the target.

Let $\alpha_{c'}$ be the probability of \eqref{agree}. In bundle
$p$ these equations are homogeneous in the source $\omega(c')$
and the independent perturbations $(e_{\ell c'})_{\ell\in\C}$.
Their rank is at most $\sum_\ell\dim D_\ell\le\Delta$. Hence
Lemma~\ref{supply} and the rounding estimate after \eqref{size} give
\begin{equation}\label{sum}
 \sum_{c'\text{ candidate in }p}\alpha_{c'}\beta_p(\omega(c'))
            \ge\tfrac18 M_i\,2^{-\Delta}\rho^r e^{-C_2\Lambda_p}.
\end{equation}
For $\ell\in\C$ put $\delta_\ell=(j(\ell)-i)/(8k)$. The probability
that \eqref{agree} holds and a fixed point of $c'$ is a witness is
\begin{equation}\label{one}
      \alpha_{c'}\beta_p(\omega(c'))\,2^{-|\C|}
                        \prod_{\ell\in\C}(1+\delta_\ell).
\end{equation}
Indeed, given both perturbations the fair offset gives a win with
probability $1/2$ unless the pair was automatically directed.
Averaging over this last choice gives $(1+\delta_\ell)/2$,
including when $j(\ell)<i$.

\smallskip
\noindent\emph{Uniqueness.}
Condition on the event in \eqref{one} whenever it has positive
probability. We claim that with probability $1-o(1)$ the point
is the unique witness in its class. Assume $m_i>0$, as otherwise
this is immediate. At $\ell$ the conditional probability of an
automatic win is $2\max\{\delta_\ell,0\}/(1+\delta_\ell)$.
Thus the expected number of automatic wins is at most
$\sum_\ell j(\ell)/(4k)\le i/2$. By Markov's inequality, deleting
their rows removes at most $il$ rows with probability $1-o(1)$,
where $l=\lceil\log k\rceil$.

Now fix the set of automatic wins, of size at most $il$. At the leaf $g$ of
$p$ the remaining rows of $R_g$ are perturbed by independent uniform
$e_{c'\ell}\in V_p$. Indeed, \eqref{agree} involves only the opposite
perturbations
$e_{\ell c'}$, and for each $e_{c'\ell}$ exactly one value of the
fair bit gives the required win on a remaining row. By
Lemma~\ref{paths}
no nonzero vector in $E_i\cap V_p^\perp$ annihilates all the remaining
rows. For any other nonzero vector each row gives an independent
fair bit. By \eqref{gap} the probability that any such vector
annihilates all the rows is at most
\[
                2^{m_i-|\C|+il}\le 2^{-4ik/u+il}=o(1).
\]
Thus the equations have full column rank, proving uniqueness.

\smallskip
\noindent\emph{Summing over the classes.}
We have $\sum_\ell\delta_\ell^2=O(u^2/k)=O(1)$. Replacing the
representatives by all main target positions in the linear sum
changes it by $O(\Delta u/k)=O(1)$. Hence
\[
 \sum_{\ell\in\C}\ln(1+\delta_\ell)
   =\frac{k\mu-ur-is}{8k}+O(1)
   \ge\frac{\mu-i}{8}-\frac{ur}{8k}-O(1).
\]
By \eqref{load}, $r\ln(2\rho)-C_2\Lambda_p\ge ur/(8k)$, which
compensates for the term involving $r$. Since
$2^{-\Delta-|\C|}\rho^r=2^{-k}(2\rho)^r$, summing \eqref{one}
using \eqref{sum} and uniqueness gives at least
\[
       c_1 B M_i 2^{m_i-k} e^{(\mu-i)/8}
                            \ge c C S\,e^{i/16}
\]
expected witnesses alone in their class, by \eqref{size} and $\mu>2i-2$.
Such witnesses in a
fixed class are mutually exclusive, so this is a lower bound on the sum of
the class
success probabilities. Different candidate classes use disjoint class pairs and
independent remaining coins. Thus the probability of no success is
at most $\exp(-cCS\,e^{i/16})$.
\end{proof}

\section{Counting translations}\label{translations}
In an ordered regular target fix the auxiliary vertices and the class
of each main vertex. These choices determine regularity, the layer $i$,
the maps $R_g$ and the candidate classes. Let $\mathcal T$ be the set of
all tuples of main points, with distinct points in each class.

For a block $b$, a depth $e\in\mathcal D_b$ and a group $f$
at depth $e$ in layer $i$, write $\mathcal R(b,e,f)$ for the
rank of the following equations on a linear map
$X:Z_{b,e,f}\to E_{i,e}$, where $\im P$ denotes the image of $P$.
\begin{equation}\label{orth}
   w\cdot Xz=0\quad
      (p\in f,\ z\in\im P_{p,b,e},\ w\in V_{p,c},\ 0\le c\le e).
\end{equation}
The total rank in layer $i$ is
\[
           \mathcal R_i=\sum_{b=0}^d\,\sum_{e\in\mathcal D_b}\,
                    \sum_{f\text{ at depth }e}\mathcal R(b,e,f).
\]

\begin{lemma}\label{shifts}
There is a vector space of translations of $\mathcal T$ of
dimension at least
\begin{equation}\label{twocosts}
                        k^2-O(i^2Lk^2/u)-\mathcal R_i .
\end{equation}
For every outcome of the remaining choices, these translations
preserve the event that no candidate class contains a witness.
\end{lemma}
\begin{proof}
Translate all target points of class $\ell$ by the same
$v_\ell\in E_{j(\ell)}\cap V_{p(\ell)}^\perp$. We have
$r+\Delta=O(ik/u)$ and $\sum_{\ell\in\C}j(\ell)\le2ik$. In layer
$j$ we have $k-m_j=O(jk/u)$ and $\dim V_p=O(jLu)=O(jk/u)$
by \eqref{width}, \eqref{scales} and \eqref{budget}. The dimension
available at this point is therefore at least
\[
              \sum_{\ell\in\C}(m_{j(\ell)}-\dim V_{p(\ell)})
                                      \ge k^2-O(ik^2/u).
\]
For each candidate class we cancel
the changes in \eqref{edge} one label component at a
time. Fix $b$, $e\in\mathcal D_b$ and a group $f$
at depth $e$ in layer $i$ containing a retained bundle. Put $Z=Z_{b,e,f}$.
Viewing $z\in Z$ as a label supported on this component, define
$\Phi_f z=(v_\ell\cdot A[\ell]z)_{\ell\in\C}$. We seek a linear map
$X_f:Z\to E_{i,e}$ such that
\begin{equation}\label{lift}
 R_f X_f=\Phi_f,\qquad
 X_f(\im P_{p,b,e})\perp\bigoplus_{a=0}^e V_{p,a}
                       \quad\text{for every retained }p\in f .
\end{equation}
We suppress $b,e$ in the notation for $X_f$ and $\Phi_f$.

Given such maps, translate each candidate class $c$ by
$x_c=\sum_{b,e}X_{g_e(p(c))}z_{c,b,e}$. Each summand lies in
$E_{i,e}$ and so is perpendicular to all later perturbations.
Thus $x_c\perp V_{p(c)}$. As the descendants of $f$ agree on $E_{i,e}$,
\[
           x_c\cdot A[c]z_\ell
                =\sum_{b,e}v_\ell\cdot A[\ell]z_{c,b,e}
                =v_\ell\cdot A[\ell]z_c .
\]
The two equal changes in \eqref{edge} cancel and both perturbation
terms are unchanged. Automatic and auxiliary comparisons are
constant on the relevant classes. The translations permute the
candidate points and preserve distinctness in each target class.
Hence they preserve the event of Lemma~\ref{miss}.

For fixed $b,e,f$ the number of independent conditions on the
$v_\ell$ in \eqref{lift} is at most
\begin{equation}\label{cost}
                \dim Z\,(|\C|-\rk R_f)+\mathcal R(b,e,f).
\end{equation}
Indeed each column of $\Phi_f$ must lie in $\im R_f$, giving
the first term. Restricting $X$ by \eqref{orth} reduces the dimension
of the possible $R_fX$ by at most $\mathcal R(b,e,f)$. Taking
the inverse image under $(v_\ell)_{\ell\in\C}\mapsto\Phi_f$ cannot increase
codimension. Intersecting these inverse images gives a subspace of target
shifts. Its dimension counts only the shifts $v_\ell$, even when
several choices of $X_f$ satisfy \eqref{lift}.

For fixed $b,e$, summing the first term of \eqref{cost} over the
groups gives, by Lemma~\ref{paths},
\[
 O\left(\frac{k x_e}{uv}\cdot i v\eta_e^2\cdot\frac{ik}{q_e}\right)
                      =O\left(\frac{i^2 k^2}{u\eta_e^2}\right).
\]
Each depth occurs a bounded number of times. Summing by
\eqref{profile} and subtracting both costs proves \eqref{twocosts}.
Every nonzero translation moves a point in an occupied class, so
the action on ordered targets is free.
\end{proof}

\begin{proposition}\label{reductionmain}
Suppose \eqref{budget}, \eqref{profile}, \eqref{prelim}
and \eqref{avoid} hold. If the maps and spaces from
Lemmas~\ref{prefixlemma} and~\ref{paths} satisfy
\begin{equation}\label{rankgoal}
                    \mathcal R_i=O(i^2 S)\qquad(1\le i\le u),
\end{equation}
then $f(k)=O(S2^k)$.
\end{proposition}
\begin{proof}
For each choice of classes and auxiliary vertices take one representative
from each orbit under the translations of Lemma~\ref{shifts}.
The total number of representatives for which \eqref{layer} selects
layer $i$ is at most
\[
                  N^k2^{-k^2+O(i^2 S)}\le\exp(C_6 i^2 S).
\]
By \eqref{order} we can take $C_6$ independent of $C$ since
$k\log(CS)=o(S)$ for fixed $C$. As $i^2 e^{-i/16}$ is bounded,
we can choose $C$ so large that
$c C e^{i/16}>C_6 i^2+1$ for every positive integer $i$.
By Lemma~\ref{miss} the probability that some regular target
has no witness is at most $u e^{-S}=o(1)$, uniformly in the exposed
auxiliary choices. Lemma~\ref{aux} handles the other targets, so
with positive probability every target has a witness.
\end{proof}

\smallskip
\noindent\emph{Choice of constants.}
Choose $W$, then $L_0,M,C_0$. Lemma~\ref{supply}
allows us to fix $\theta$ and then $A_0$. Take $M_*$ large
enough for Lemma~\ref{aux}. This determines $C_3,C_4$. Fix
$\varepsilon$ with $1000\varepsilon\le1/32$, then $K,H,C_5$. For the sharper
bound
choose $J$ and then $s_*$ as in Section~\ref{reduction}. Take $P$ sufficiently
large and choose $C$ last.

\begin{corollary}\label{weaker}
For $u=2^d$ satisfying \eqref{budget} with $L=d+1$ we have
\[
       f(k)=O\left(2^k\left(L\frac{k^2}{u}+L^2ku\right)\right).
\]
In particular $f(k)=O(k^{3/2}(\log k)^{3/2}2^k)$.
\end{corollary}
\begin{proof}
Take $\eta_a=1$, $e_b=d-b$ and $\widetilde V_{p,a}=I_{i,a}$.
Then \eqref{prelim} and \eqref{avoid} are immediate. For
\eqref{orth} take bases separately in each bundle. By
\eqref{sourcewidth} and \eqref{width} the label block spans
$O(i2^b)$ dimensions and the perturbations through depth $d-b$
span $O(iL2^{d-b})$. Hence
\begin{equation}\label{plaincount}
 \mathcal R_i\le B\sum_{b=0}^d O(i2^b)\,O(iL2^{d-b})
                               =O(i^2 L^2ku).
\end{equation}
This gives \eqref{rankgoal}, so Proposition~\ref{reductionmain}
applies. Taking the largest $d$ with $L_0(d+1)2^{2d}\le k$ gives
$L\asymp\log k$ and $u\asymp\sqrt{k/\log k}$, balancing the two terms.
\end{proof}

\section{Choosing the labels and perturbations}\label{reduction}
The factor $L^2$ in \eqref{plaincount} comes from the size of the
perturbation spaces and the sum over blocks. Summing over blocks
also gives the factor $L$ in \eqref{twocosts}. We now take $L=1$,
so $v=u$ and $S=k^2/u+ku$, keeping $u$ free in the range \eqref{budget}.
Put
\[
 s_a=\min\{a,d-a\},\quad h_a=s_a+2,\quad
 \eta_a=1+\tfrac1{100}\min\{s_a,|a-d/2|\}.
\]
These numbers satisfy \eqref{profile} since $\sum_a\eta_a^{-2}$
is bounded by six copies of $\sum_{j\ge0}(1+j/100)^{-2}$.
The minimum at $d/2$ lets us change the construction there.
At depth $a$ the label dimension grows by a factor $\eta_a^2$,
while the codimension bound decreases by a factor $\eta_a^4$.
Thus solving $R_fX_f=\Phi_f$ imposes $O(i^2 k^2/u)$ conditions
in total. To obtain \eqref{balance} we need to bound the rank
in \eqref{orth}.

For spaces $U,V$ write $U\otimes V$ for the span of the coefficient
matrices $wz^{\mathsf T}$ with $z\in U$, $w\in V$. Thus $\dim(U\otimes
V)=\dim U\dim V$, by taking bases. Since different $I_{i,c}$ use
disjoint coordinates, the rank in \eqref{orth} for a group $f$ is exactly
\begin{equation}\label{tensor}
       \mathcal R(b,e,f)=\sum_{c=0}^e
          \dim\left(\sum_{p\in f}\im P_{p,b,e}\otimes V_{p,c}\right).
\end{equation}
We choose the two factors together. The first map of block $b$
must keep the rank in \eqref{tensor} small and preserve most of
the rank of the labels. To recover the remaining rank we give
the block a second image higher in the tree, where it meets
fewer perturbations.

Throughout this section fix a layer $i$. For block $b$ put
\[
       a=d-b,\qquad x=x_a,\quad y=y_a=2^b,\quad h=h_a,
       \qquad N_a=u y=x y^2 .
\]
Fix a sufficiently large perfect square $s_*$ and take
\[
 e_b=\begin{cases}
 a,&s_a<s_*,\\
 a-\lceil32\log h_a\rceil,&s_a\ge s_* .
 \end{cases}
\]
Thus $a-e_b\le s_a\le b$. Each depth occurs in at most ten sets
$\mathcal D_b$, since $a-32\log h_a$ has slope at least $1/2$ on
each half of $[s_*,d-s_*]$. When $e_b=a$ we use a single map as in
Lemma~\ref{prefixlemma} and take
$\widetilde V_{p,a}=I_{i,a}$, keeping the present profile. For $e_b<a$ we
first arrange \eqref{prelim} for the labels and
\eqref{avoid} for the perturbations. We then identify the terms of
\eqref{tensor}
for which we need a better bound than counting separately in the bundles.

\subsection*{Distributing the eligible positions}
Suppose $e_b<a$. Each depth-$e_b$ group contains
$2^{a-e_b}\le2h^{32}$ groups at depth $a$, each with at most $Mu$ eligible
positions. For $a\le d/2$ each such group is one part. Otherwise split
it in tree order into parts of size $n_a$, a power of two chosen in
Section~\ref{leaves} with
\begin{equation}\label{partsize}
                    y^2\le n_a\le y^{5/2},\qquad n_a/y\le u .
\end{equation}

We add sets to $\mathcal F_b$ in Section~\ref{auxiliary} so that
in each group at depth $e_b$ we may set aside at most $2Mu$
eligible positions and have at most
\[
         J(b+1)\ \text{per bundle},\qquad
         n_a/y\ \text{per part if }a>d/2
\]
among the rest. Here $J$ is a sufficiently large integer. For each
bound let $m$ be the size of a set of bundles
and $T$ its bound, so $(m,T)=(1,J(b+1))$ or $(n_a,n_a/y)$.
Include every union of $\lceil Mu/T\rceil$ such sets in the group,
or the entire group if it contains fewer sets. If the sets
exceeding their bound together contained more than $Mu$ eligible
positions, at most $\lceil Mu/T\rceil$ of them would already do
so. This would contradict regularity. Thus we can set aside all
positions in these sets, for both bounds.

Since $m/T\le y$ and $T\le u$ for large
$k$, each union has size at most $(M+1)uy\le2(M+1)u q_{b-1}$. Put
$F=2^{a-e_b}\le2h^{32}$. Unless the whole group is taken, the natural
logarithm of
the number of unions in this group is at most
\[
              \left\lceil\frac{Mu}{T}\right\rceil
                       \ln\left(\frac{e\, y F T}{M m}\right).
\]
For bundles this is $O(Mu(b+\log J)/(J(b+1)))$ since $h\le b+2$.
For parts it is $O_M(u\log(2h)/2^b)$ by \eqref{partsize}.
Choosing $J$ large in terms of $M$, then $s_*$ large, makes both
at most $u$. There are only polynomially many groups and layers,
so the total is at most $e^{2u}$, as required by \eqref{families}.

\subsection*{The first map of a block}
Omit the entries set aside in each list. The same maps must work for
all remaining lists. Give each part its own binary vector space and
assign to every bundle $p$ in the part a subspace $U_p$ of this space.
For every remaining list of length $n$ in a part and every subspace
$F$ of dimension at most $n$ in its space, we require that all but
$nh^{-50}$ entries lie in bundles satisfying
\begin{equation}\label{test}
                    \dim((U_p+F)/F)\ge i y h^{60}.
\end{equation}
The second map will recover the rank lost on the exceptional entries.

\begin{lemma}\label{firstmap}
Given \eqref{test} with the stated exceptions, we can choose
$P_{p,b,a}$ so that in each group at depth $a$ the loss on every
remaining list of length $n$ is at most $nh^{-36}$. For
\eqref{tensor} we may replace the images of these maps
by the spaces $U_p$, adding the bounds over the parts.
\end{lemma}
\begin{proof}
In each part choose independent uniform linear maps $Y_{i,b}\to U_p$.
Fix a list of length $n$ and retain a basis from each bundle. The
images are independent and uniform in the respective spaces. Let $F$ be the
span of the images exposed so far. In a fixed order expose the image of the
first
unexamined basis entry whose bundle $p$ satisfies \eqref{test}. If none
exists, at most $nh^{-50}$ entries remain. The choice uses only earlier
images, so the next image is uniform in $U_p$ and lies in $F$ with
probability at most $2^{-iyh^{60}}$. Specifying the steps at which this
happens bounds the probability of more than $nh^{-40}$ such steps by
$2^{n-niyh^{20}}$.

The number of lists of length $n$ in the part is at most
$2^{O(n(b+1+iq_b))}$. Indeed the logarithm of the number of
bundles is $O(b+1)$, by $d\le2b$ in the first half of the tree
and by \eqref{partsize} in the second. Since $q_b\le yh^4$,
we can sum over all lists and lengths and fix the maps separately
in every part. The losses add over parts.

In each group $f$ at depth $a$ compose with a common uniform map
from the direct sum of the part spaces to $Z=Z_{b,a,f}$. As in
Lemma~\ref{prefixlemma}, on a list of length $n\le Mu$ the
probability of losing at least $w=\lfloor nh^{-40}\rfloor+1$
further dimensions is at most
$2^{(n-\dim Z)w}\le2^{-Piun/(2h^{40})}$ for $P\ge2M$.
There are at most $2^{O(n(d+iq_b))}$ lists. We can sum over them
since $dh^{40}/u=o(1)$ and $q_b h^{40}/u\le h^{44}2^{-s_a}$
is arbitrarily small for large $s_*$. The total loss is at most
$n(h^{-50}+2h^{-40})\le nh^{-36}$. A common linear map on the
first factor cannot increase the dimension in \eqref{tensor}.
\end{proof}

Each restored entry adds at most
one kernel dimension. At depth $e_b$ the loss is therefore at most $2^{a-e_b}Mu
h^{-36}+2Mu\le4Mu$ per group. This gives \eqref{prelim}, so
Lemma~\ref{prefixlemma} supplies the second map and \eqref{prefix}.

\subsection*{The perturbations in one group}
For the next lemma write $N=N_a$, $t=t_a$, $D=\dim I_{i,a}$ and
$\epsilon=\epsilon_a$. We have
\begin{equation}\label{increment}
                D=O(ik/q_a)=O\left(i\,\frac{k}{u^2}\frac{N}{\eta_a^4}\right)
\end{equation}
by the definition of $m_{i,a}$ and the bounded ratios of consecutive $q_a$.
Suppose $s_a\ge s_*$. In each part of size $n$ the
spaces $W_p$ will lie in a common coordinate space of dimension between $n$ and
$4n$. For some integer $z$ we will have
\begin{equation}\label{localavoid}
  \#\{p\text{ in the part}: U\cap W_p^\perp\ne\{0\}\}\le h^{-12}n
                            \qquad(\dim U\le z)
\end{equation}
for every subspace $U$ of that space. We need \eqref{avoid}
up to dimension $t$ in the whole group.
Since families of low rank take fewer bits to specify, we
count possible violations by rank.

\begin{lemma}\label{amplify}
Suppose \eqref{localavoid} holds in every part and
\[
    1\le z\le t,\qquad n\ge Nz/t,\qquad
                   \log(2\min\{t,n\})=O(h).
\]
There are $O((1+D/N)t/(\epsilon z))$ linear maps $T_j$ from the
direct sum of the part spaces to $I_{i,a}$, common to the group,
such that $\widetilde V_{p,a}=\sum_j T_j W_p$ satisfies
\eqref{avoid}.
\end{lemma}
\begin{proof}
Choose the maps independently and uniformly. Failure supplies a
nonzero vector $b_p$ at each of more than $\epsilon N$ bundles,
all lying in a space of dimension at most $t$, with
$b_p\perp T_jW_p$ for every $j$. Keep the parts with at least
$\epsilon n/2$ such bundles. They contain at least $\epsilon N/2$
of the vectors.

In each retained part put $\delta=h^{-8}$. Repeatedly delete at most
$\delta n$ vectors if this decreases the rank to at most half its current value.
The initial rank is at most $\min\{t,n\}$, so $O(h)$ steps
remove $O(h^{-7})n<\epsilon n/2$ vectors, since $\epsilon\ge\varepsilon h^{-2}$.
Let $\mathcal I$ index the remaining vectors in this part and let $r>0$ be their
rank. We claim that
\begin{equation}\label{localrank}
         \dim\sum_{p\in\mathcal I}\langle b_p\rangle\otimes W_p
                                     \ge n\min\{r,z\}/4 ,
\end{equation}
where $\langle b_p\rangle$ is the line spanned by $b_p$.

Put $w=\min\{\lceil r/2\rceil,z\}$. Since deleting at most $\delta n$
vectors leaves rank at least $r/2$, we can take disjoint independent
lists of length $w$ until they contain more than $\delta n$ vectors.
A uniform linear map from the span of the $b_p$ to $\F^w$ takes
each list to a basis with probability $\prod_{j=1}^w(1-2^{-j})\ge1/4$,
since $\prod_{j=2}^w(1-2^{-j})\ge1-\sum_{j=2}^w2^{-j}$. Fix a map for which
at least a quarter of the lists give bases and write $b'_p$ for
the images.

Choose $X$ uniformly among the linear maps from $\F^w$ to the
part space satisfying $Xb'_p\perp W_p$ for all $p\in\mathcal I$.
By \eqref{localavoid} applied to $\im X$, at most $h^{-12}n$
images $Xb'_p$ are nonzero. For fixed $p$, $Xb'_p$ is uniform
on a subspace, so it is either always zero or nonzero with
probability at least $1/2$. Taking expectations, all but at most
$2h^{-12}n$ of the $b'_p$ lie in the common kernel of these maps. The
disjoint lists giving bases contain more than $\delta n/4$ indices in total.
Since
$2h^{-12}<\delta/8$, at least half of one basis lies in this
kernel. Thus the equations on $X$ have rank
at least $nw/2$, since the part space has dimension at least $n$. As in
\eqref{tensor} this rank is the dimension for the projected vectors,
which cannot exceed the original dimension. This proves \eqref{localrank}.

If any retained part has $r<z$, keep just that part. Its vectors
have rank $R=r$ and give dimension at least $nR/4\ge NzR/(4t)$.
Otherwise keep all retained parts. There are at least
$\epsilon N/(2n)$ of them, and their dimensions add because their
spaces are in separate summands. This gives at least $\epsilon Nz/8$.
In either case the vectors kept have total rank $1\le R\le t$
and impose at least $\epsilon NzR/(8t)$ independent equations
on each $T_j$, since their coefficient matrices are the transposes
of those in \eqref{localrank}.

Count only assignments of rank $R$ imposing at least this many equations.
There are at most $2^{DR+N(R+1)}$, by specifying a basis
and, at each bundle, coefficients or absence. For each such assignment a
uniform $T_j$ satisfies its equations with probability at most $2^{-\epsilon
NzR/(8t)}$. Taking a sufficiently
large constant in the number of independent maps makes the sum
over assignments and $R$ less than one.
\end{proof}

For $s_a<s_*$ take $\widetilde V_{p,a}=I_{i,a}$. Otherwise apply
Lemma~\ref{amplify}.
Lemma~\ref{paths} then gives \eqref{width}.

\subsection*{The pairs of depths that remain}
For block $b$ and perturbations at depth $c\le a$, counting the
equations separately in each bundle of the layer gives, for
either map whenever $c$ is at most its depth,
\begin{equation}\label{separate}
 O(i^2 k q_b x_c\eta_c^{12})
           =O\big(i^2ku\,\eta_a^{16}2^{-4(a-c)/5}\big)
\end{equation}
by \eqref{sourcewidth}, \eqref{width}, $\eta_b=\eta_a$ and
$1.01^{12}<2^{1/5}$. Summing over $c$ with $a-c\ge32\log h_a$ gives
$O(i^2ku\,h_a^{-9})$,
since $16-4\cdot32/5<-9$. The sum over $a$ is $O(i^2ku)$ and covers every second
map. The same bound follows from \eqref{separate}
when $s_a<s_*$ or $s_c<s_*$. In the latter case fix $c$
and use $\eta_a\le 1+(s_c+a-c)/100$. For $c\le d/2<a$, sum first
over $c$ and use $\eta_a\le1+(a-d/2)/100$. This explains the minimum at the
middle in the definition of $\eta_a$.

Thus we need to construct the spaces for \eqref{test} and
\eqref{localavoid}, and to improve \eqref{separate} only for the
first map at pairs satisfying
\begin{equation}\label{near}
 s_a,s_c\ge s_*,\qquad 0\le a-c<32\log h_a,\qquad
              c\le a\le d/2\ \text{or}\ d/2<c\le a .
\end{equation}
Here $h_c\asymp h_a$. We will obtain a saving exponential in
$s_a$, which absorbs every fixed power of $h_a$. We retain the
factor $1+D/N=O(i(1+k/u^2))$ from \eqref{increment} in the number
of maps in Lemma~\ref{amplify}, since $ku(1+k/u^2)=S$.

\section{Polynomial evaluations}
Both halves of the tree use consecutive powers of a field
generator. Our first lemma controls the ranks of the labels and
perturbations. The
second bounds the rank of the equations on a translation.

Write $\mathbb F_Q$ for the field with $Q=2^m$ elements and
$\alpha$ for a generator of its multiplicative group. Recall
that the roots of $X^{2^m}-X$ in a splitting field are distinct
and form a field, contained in $\mathbb F_{2^{m'}}$ when $m\mid m'$.
For the existence of $\alpha$, let $l$ be the least common
multiple of the element orders. There is an element of order $l$,
obtained by multiplying elements of the maximal prime power
orders dividing $l$. These are powers of suitable group elements.
Since $X^l-1$ has at most $l$ roots, $l=Q-1$.

\begin{lemma}\label{det}
Let $f_1,\ldots,f_z\in\mathbb F_Q[X]$ have degrees less than
$D\le Q-1$. If they are linearly independent over $\mathbb F_Q$, then
\[
                 \det(f_j(\alpha^r X))_{0\le r<z,\ 1\le j\le z}
\]
is a nonzero polynomial of degree at most $zD$. At any point
where the matrix has rank at most $z-w$, this polynomial has a
zero of multiplicity at least $w$.
\end{lemma}
\begin{proof}
Change the polynomial basis to give distinct leading degrees
$d_j$. The top coefficient is a nonzero multiple of the Vandermonde
determinant on the distinct $\alpha^{d_j}$. For the last assertion
apply constant row operations to make $w$ rows vanish at the point
and factor a linear term from each.
\end{proof}

For consecutive evaluations in subspace designs, see
\cite[Section~6.1 of the full version]{B}. We
need the following consequence for \eqref{localavoid}. Take $D$ sequences of
$W\ge z$ consecutive
powers of $\alpha$ with all $DW$ points distinct. Fix a binary
subspace $U$ of dimension at most $z$ in the space of polynomials
over $\mathbb F_Q$ of degree less than $D$. The fraction of sequences on
which some nonzero member of $U$
vanishes identically is at most
\begin{equation}\label{fraction}
                              \frac{z}{W-z+1}.
\end{equation}
For $U\ne0$ take a basis of its $\mathbb F_Q$-span, of size $z'\le z$.
If a nonzero member of $U$ vanishes on a sequence, the evaluations
of the basis polynomials are linearly dependent on every $z'$ consecutive
points of that sequence. Thus each such sequence gives $W-z'+1$
distinct roots of the determinant in Lemma~\ref{det}, whose degree
is at most $z'D$.

\subsection*{Products of evaluations}
For the passage from field products to binary coordinates we use an idea
from the
study of products of codes \cite{R}.
Let $E\subseteq\{0,\ldots,Q-2\}$ and let $R,W,D$ be positive
integers. For each bundle $p$ take starting exponents $v_p,w_p$.
Let $L_p$ be the $\mathbb F_Q$-span of the vectors
\[
          (T_1^e)_{e\in E},\qquad T_1=\alpha^{v_p+j_1},\qquad 0\le j_1<R ,
\]
regarded as a binary space. Let $W_p$ be the binary row space of
the map taking the $D$ coefficients of a polynomial of degree less
than $D$ to its values at
\[
                       T_2=\alpha^{w_p+j_2},\qquad 0\le j_2<W .
\]
The coefficients may lie in $\mathbb F_Q$ or in $\F$. In both
cases write the outputs, and any field inputs, in a fixed binary
basis of $\mathbb F_Q$.

\begin{lemma}\label{products}
Suppose $v_p-\lambda w_p$ is constant over the bundles considered,
where $\lambda=2^\ell$ for some integer $\ell\ge 0$. Then
\begin{equation}\label{powers}
 \dim\sum_p L_p\otimes W_p
 \le m^2(R+\lambda W)
      \max_{0\le j<m}\big|\{0,\ldots,D-1\}+2^j E\bmod (Q-1)\big|.
\end{equation}
Here the sum inside the maximum is taken modulo $Q-1$.
Write the exponents in $E$ using $m$ binary digits and fix $1\le l\le m$.
Suppose that in each cyclic interval of $l$ consecutive digits at
least $g$ places are zero throughout $E$. If $D\le2^{m-l}$,
the maximum is at
most $2Q\,2^{-g}$.
\end{lemma}
\begin{proof}
Extend scalars of the binary matrices to $\mathbb F_Q$, which
preserves rank. For each field coordinate change from its binary
coordinates to its $m$ conjugates under squaring. If $(\beta_j)_{0\le j<m}$
is the binary basis, the change of coordinates has matrix
$(\beta_j^{2^r})_{0\le r,j<m}$. A dependence of the rows would
give a nonzero polynomial $\sum_r a_r X^{2^r}$ vanishing on the
basis and hence on the whole field by additivity. This is impossible
by its degree.

In the first factor, multiplying a vector by a field scalar
scales its conjugates separately. Thus in coordinate group $r$
we use the vectors $(T_1^{2^r e})_{e\in E}$. In the second factor
change coordinates in the outputs and, for field coefficients,
in the inputs as well. The $t$-th conjugate of the evaluation
of $\sum_{j'=0}^{D-1}a_{j'}X^{j'}$ is
$\sum_{j'=0}^{D-1}a_{j'}^{2^t} T_2^{2^t j'}$. Its row is supported
on the $t$-th group of input coordinates, or on the original
coordinates if the coefficients are binary. Hence it suffices
to add, over the $m^2$ pairs $(r,t)$, the ranks of the vectors
with coordinates
\[
                    T_1^{2^r e} T_2^{2^t j'}\qquad(e\in E,\ 0\le j'<D).
\]
We have $T_1=\alpha^\xi T_2^\lambda$ with
$\xi=v_p-\lambda w_p+j_1-\lambda j_2$. Hence $\xi$ takes at most
$R+\lambda W$ values. For fixed $\xi$ these coordinates
are constant multiples of $T_2^{\lambda 2^r e+2^t j'}$. The rank
is at most the number of distinct exponents modulo $Q-1$, since
equal exponents give proportional columns. Dividing the exponents
by $2^t$ modulo $Q-1$ and using $2^m\equiv1\pmod{Q-1}$ gives
\eqref{powers}.

Multiplication by two modulo $2^m-1$ rotates the $m$ binary digits.
Thus the top $l$ digits after any rotation have at most $2^{l-g}$
possibilities. For fixed top digits the exponents lie in an
interval of length $2^{m-l}$, which at most doubles on adding
$\{0,\ldots,D-1\}$. This proves the last assertion.
\end{proof}

\subsection*{Several copies of a space}
We use the following observation twice. For a subspace $F$ of a
direct sum of $r$ spaces, intersect $F$ with the first $j$ summands and
project to summand $j$, calling the result $F_j$. Then
$\sum_j\dim F_j=\dim F$. Applying the same argument to the
intersection of $F$ with a direct sum of subspaces $U_j$ gives
\begin{equation}\label{filter}
 \dim\left(\frac{\big(\bigoplus_j U_j\big)+F}{F}\right)
                 \ge\sum_j\dim((U_j+F_j)/F_j).
\end{equation}
Indeed each of the projections for the intersection lies in
$U_j\cap F_j$.

\section{Near the root}\label{root}
Suppose $s_*\le a\le d/2$, so $x=2^a\le
y=2^b$, $h=a+2$ and a part is a whole group of $N_a$ bundles. We use one field
throughout this half. Its degree $m$ may far exceed $a$. To absorb the factor
$m^2$ in \eqref{powers}, we use field coefficients for perturbations
and all $m$ binary dimensions of a field line for
labels.

Throughout this half let $H_0$ be the largest power of two at
most $d$ and put
\[
                Q=2^m=8u^2/H_0,\qquad H_0\le m\le4H_0 .
\]
In each tree divide the bundles into consecutive sets of size $H_0$.
Since $H_0$ divides $N_a$, each group is a union of whole sets. Within
each group number the sets from zero and give each bundle the index $t$
of its set. Thus the indices in nested groups differ by a constant on
the smaller group. Fix a generator $\alpha$ of $\mathbb F_Q^*$ throughout
this half.

\subsection*{The perturbations}
For a bundle $p$ of index $t$ use the binary row space $W_p$ of
evaluation of polynomials with $N_a/H_0$ field coefficients at
\[
                         \alpha^{tx+j},\qquad 0\le j<x.
\]
Thus $W_p^\perp$ consists of the polynomials vanishing at these
points. The binary dimension of the coefficient space is $mN_a/H_0$,
between $N_a$ and $4N_a$. Put $z=\lfloor x/h^{20}\rfloor$.
The evaluation sequences for different indices are disjoint
since $x N_a/H_0=Q/8$. Each is repeated $H_0$ times, so
\eqref{fraction} gives \eqref{localavoid} with exceptional
fraction at most $z/(x-z+1)\le h^{-12}$. Apply
Lemma~\ref{amplify} with $n=N_a$, using $z\le t_a$ and
$\log(2t_a)=O(h)$. By \eqref{increment}, $\widetilde V_{p,a}$
is a sum of $i(1+k/u^2)h^{O(1)}$ common images of $W_p$, where
$h^{O(1)}$ denotes a bound by a fixed power of $h$ times an
absolute constant.

\subsection*{The labels}
Number binary digits starting at zero. Let $E$ consist of the
exponents below $Q-1$ with all digits in places divisible by
four fixed to zero. We will use the fact that the first $l$
allowed exponents are $O(l x^{3/4})$ for $l=O(x^2)$. Indeed among
the lowest $3a$ digits at most $\lceil3a/4\rceil$ are forbidden,
so $\lceil\log l\rceil+\lceil3a/4\rceil$ digits suffice for large
$a$. There is room since $u\ge x^2$ and $Q>2^{3a}$ for large $a$.

Put $R=x h^{64}$ and take the field span $U_t^0$ of
\[
                  ((\alpha^{tx+j})^e)_{e\in E},\qquad 0\le j<R.
\]
It has field dimension $R$ by the Vandermonde determinant, since
$|E|\ge R$ and the $\alpha^e$ are distinct. Also
$x N_a/H_0+R<Q-1$. The next lemma allows arbitrary binary subspaces.

\begin{lemma}\label{rootrank}
Let $F$ be a binary subspace of $\mathbb F_Q^E$ of dimension
$n'\le C_7 m x^2$ for a fixed $C_7$. At most
$O(n' x^{3/4}/(mx))$ indices $t$ satisfy
\[
                        \dim_{\F}((U_t^0+F)/F)<mR/128 .
\]
\end{lemma}
\begin{proof}
Assume some index is counted. Starting with $H'=0$, repeatedly adjoin
any counted space $U_t^0$ that adds at least $R/8$ field dimensions. At each
step $\dim_{\F}H'$ increases
by at least $mR/8$ and $\dim_{\F}((H'+F)/F)$ by less than $mR/128$.
Thus $\dim_{\F}(H'\cap F)$ grows by at least $mR(1/8-1/128)$.
There are $O(n'/(mR))$ steps, each adding at most $R$ field dimensions.
Thus $R\le D'=\dim_{\mathbb F_Q}H'=O(n'/m)$.

Choose $R/4$ independent field functionals annihilating $H'$,
supported on the first $D'+R/4$ allowed exponents. This is
possible since annihilating $H'$ imposes at most $D'$ conditions.
Read the coefficients of these functionals as polynomials on the
indicated exponents. Their degrees are $O(D'x^{3/4})<Q-1$.
At termination each counted space $U_t^0$ adds fewer than $R/8$
field dimensions to $H'$. Since the functionals vanish on $H'$, the
evaluation matrix on the $R$ points defining $U_t^0$ has rank at most
$R/8$. The same holds on any $R/4$ consecutive points among them. By
Lemma~\ref{det} the determinant has multiplicity at least
$R/8$ at each of the first $3R/4$ points. Each point occurs for at most $1+R/x$
indices. Thus if $m'$ indices are counted,
\[
                  m'\frac{3R}{4}\frac R8
                    \le (1+R/x)\,O(R D'x^{3/4}),
\]
as required.
\end{proof}

For each bundle $p$ of index $t$ take $U_p$ to be the direct sum
of $r=\lceil iy/(mx)\rceil$ copies of $U_t^0$. In \eqref{test}
we have $n\le Mu$ and $u/r\le mx^2$. In \eqref{filter} at most
$r/4$ summands have $\dim F_j>4Mmx^2$. If \eqref{test} fails,
at least $r/2$ of the other summands must fail the dimension bound
$mR/128$, since $rmR\ge iy h^{64}$. Apply Lemma~\ref{rootrank}
with $C_7=4M$ and sum over the summands. There are $H_0$ bundles
per index and at most $J(b+1)$ entries per bundle. The number of
failing entries is at most
\[
 O\left(\frac{(b+1)H_0 n x^{3/4}}{r m x}\right)
        \le O\left(\frac{n(b+1)^2 x^{3/4}}{y}\right)\le nh^{-50},
\]
since $H_0\le d\le2b$ and $y=2^b\ge x$. This proves the estimate
required in Lemma~\ref{firstmap}.

\subsection*{Counting the equations}
Take a pair in \eqref{near} with $c\le a\le d/2$. On a group at
depth $a$ apply Lemma~\ref{products} to one copy of $U_t^0$ and
the evaluations for the ancestor at $c$. We have
\[
          \lambda=x_a/x_c,\qquad W=x_c,\qquad
          D=N_c/H_0=Q/(8x_c).
\]
The condition on the starting exponents follows from the constant
difference of indices. Since $c>a-32\log h$, we have
$D\le Q2^{-\lfloor a/2\rfloor}$ for large $a$. Each cyclic
interval of $\lfloor a/2\rfloor$ digits contains at least
$a/8-O(1)$ places fixed to zero on $E$, even if it crosses the
end of the string. Restoring the copies, the dimension for this
group is at most
\begin{align*}
   i(1+k/u^2) h^{O(1)}\left(1+\frac{iy}{mx}\right)m^2 x Q\,x^{-1/8}
       &\le i^2(1+k/u^2) N_a u\, h^{O(1)} x^{-1/8}.
\end{align*}
Indeed $Q=8N_a x/H_0$, $m/H_0=O(1)$ and
$mx/y=O(h)$ since $d=2a+\log(y/x)$. The last map in
Lemma~\ref{firstmap} and the maps in Lemma~\ref{amplify}
are common on this group. Passing to subspaces can only
decrease the dimension.
There are $A x$ groups with $A x N_a=B$. The saving $2^{-a/8}$
allows us to sum over $a$ and the $O(\log h)$ choices of $c$,
giving $O(i^2(1+k/u^2)k u)=O(i^2S)$ as required.

\section{Near the leaves}\label{leaves}
Suppose $a>d/2$ and $b=d-a\ge s_*$. Now $x=2^a$ can be much larger
than $y=2^b$. Put $h=b+2$. We use a field of degree $O(b)$ in each part, however
large $a$ is. To match the points used by the perturbations at every depth
$c$ in
\eqref{near}, we arrange that at most two fields occur among these depths
and give
the label a factor for each.

\subsection*{The parts and the fields}
Partition the integers
$s_*\le b<d/2$ into consecutive intervals
\[
                     j^2\le b<(j+1)^2 ,
\]
truncating the last interval. For an interval $I$ let $l$ and
$r$ be its first and last integers. Put
\[
  \tau_I=2^{\lfloor l/100\rfloor},\qquad n_I=2^{2r}\tau_I,\qquad
  W_I=\tau_I\,2^{\lceil20\log(r+2)\rceil},\qquad
  Q_I=2^{m_I}=2n_I W_I .
\]
Use parts of size $n_a=n_I$, aligned from the start of each tree.
Write $I^+$ for the next interval. For the last interval use a copy with
the same parameters and separate numbering, only for the second label
factor. Write
$\tau=\tau_I$ and $\tau_+=\tau_{I^+}$.

For $b\in I$ the endpoints of both intervals differ from $b$ by
$O(\sqrt b)$. Thus, uniformly as $b$ grows,
\begin{equation}\label{sizes}
 \tau=y^{1/100+o(1)},\qquad
 \tau\le\tau_+=\tau^{1+o(1)},\qquad
 y^2\tau\le n_I\le n_{I^+}=y^2\tau^{1+o(1)} .
\end{equation}
In particular \eqref{partsize} holds, and $n_I$ divides $N_a$
since both are powers of two and $N_a=x y^2\ge y^3$. The parts
are the same throughout an interval, and each lies in one part
for the next interval. Also if \eqref{near} holds in this half,
$d-c$ belongs to $I$ or $I^+$, since a full next interval has
length greater than $32\log h$ for large $b$.

In each part give its bundles distinct numbers $v_I(p)$ from $0$
to $n_I-1$, common to all depths in $I$. Take a generator
$\alpha_I$ of $\mathbb F_{Q_I}^*$ and put
\[
                         X_p=\alpha_I^{v_I(p)W_I}.
\]
For the perturbations take the binary row space $W_p$ of evaluation
of polynomials with $n_I$ binary coefficients at
$X_p\alpha_I^j$, $0\le j<W_I$. The evaluation sequences
are disjoint since $n_I W_I=Q_I/2$. By \eqref{fraction} we have
\eqref{localavoid} with $z=\tau$, as $\tau/(W_I-\tau+1)\le h^{-12}$.
Also $\tau\le t_a$, $n_I\ge y^2\tau\ge N_a\tau/t_a$ and
$\log(2n_I)=O(h)$.
Thus Lemma~\ref{amplify} gives the perturbation
spaces as subspaces of a sum of
\begin{equation}\label{copies}
                         i(1+k/u^2)(x_a/\tau_I)\,h^{O(1)}
\end{equation}
common images. This works for every numbering. We choose the
numberings to give rank to the labels.

\subsection*{Pairing the points}
Choose the numberings from the last interval backwards, starting
with any numbering for the extra copy. In a part for $I$ the
values $Y_p=\alpha_{I^+}^{v_{I^+}(p)W_{I^+}}$ are therefore fixed
and distinct. Work in a common extension $\mathbb K$ of the two
fields of binary degree $\operatorname{lcm}(m_I,m_{I^+})=O(h^2)$.

\begin{lemma}\label{matching}
There is a bijection between the bundles of the part and the
available $X$-values such that every nonzero polynomial
$F\in\mathbb K[X,Y]$ of total degree at most $\tau^{12}$ satisfies
\[
                         \#\{p:F(X_p,Y_p)=0\}\le \tau^{30}.
\]
\end{lemma}
\begin{proof}
Take a uniform bijection. Put $D=\tau^{12}$ and $t=\tau^{30}/2$.
For a fixed $F$, at most $D$ values of $Y_p$ make $F(X,Y_p)$
identically zero, by considering a nonzero coefficient in
$\mathbb K[Y]$. Each other bundle has at most $D$ partners giving
a root. Specifying $t$ such bundles and their partners bounds the
probability of at least $t$ such matches by
\[
     \binom{n_I}{t}\frac{D^t}{n_I(n_I-1)\cdots(n_I-t+1)}
                         =\frac{D^t}{t!}\le(eD/t)^t .
\]
There are at most $|\mathbb K|^{\binom{D+2}{2}}=2^{O(h^2D^2)}$
polynomials. Since $h^2D^2=o(t)$ and $D+t\le\tau^{30}$, the
union bound proves the lemma.
\end{proof}

Choose such a pairing in each part. We next show why one pairing
suffices for all the subspaces $F$ in \eqref{test}.

\subsection*{Rank of the labels}
For interval $I$ take a set $E_I$ of $\lceil\tau^{8/5}\rceil$
exponents below $\tau^8$, allowing ones only in digit places
divisible by four. There are $\tau^2$ such exponents to choose from, since among
the first $8\log\tau$ digits we may use $2\log\tau$ of them.
Let $U_{I,p}$ be the field span of the vectors
\[
                   ((\alpha_I^r X_p)^e)_{e\in E_I},
                                  \qquad 0\le r<\tau .
\]
Use the same rule in $I^+$ with $Y_p$ and $\tau_+$. Since
$\tau_I^8<Q_I-1$ in each interval, the powers of the generator
indexed by the chosen exponents are distinct. The two spaces have
field dimensions $\tau$ and $\tau_+$ by Vandermonde.
Take the binary tensor product
\[
               U_p^0=U_{I,p}\otimes_{\F} U_{I^+,p}
        \ \le\ \mathbb F_{Q_I}^{E_I}\otimes_{\F}
                           \mathbb F_{Q_{I^+}}^{E_{I^+}} .
\]

\begin{lemma}\label{grid}
For every binary subspace $F$ of this ambient space of dimension
at most $\tau^{31/10}$, at most $\tau^{30}$ bundles in the part
satisfy $\dim_{\F}((U_p^0+F)/F)<\tau\tau_+$.
\end{lemma}
\begin{proof}
Map a pure tensor $v\otimes w$ to $(v_e w_f)_{e,f}$ in
$\mathbb K^{E_I\times E_{I^+}}$ and extend linearly over $\F$.
Let $F'$ be the $\mathbb K$-span of the image of $F$, so
$\dim_{\mathbb K}F'\le\tau^{31/10}$. It suffices to show that
the $\tau\tau_+$ vectors
\[
       \big((\alpha_I^r X_p)^e(\alpha_{I^+}^s Y_p)^f\big)_{e,f},
                  \qquad 0\le r<\tau,\quad 0\le s<\tau_+,
\]
are independent modulo $F'$ for all but $\tau^{30}$ bundles.
Indeed a binary relation modulo $F$ on the corresponding pure
tensors would give such a relation modulo $F'$.

Identify the annihilator of $F'$ with polynomials supported on
$E_I\times E_{I^+}$. Row reduction gives a basis with distinct
lexicographic leading monomials. At most $\tau^{31/10}$ monomials
are missing among the leading terms. We can choose $\tau$ first
exponents $e$, each with $\tau_+$ different second exponents $f$
among the leading terms. Otherwise their total number is at most
$\tau|E_{I^+}|+\tau_+|E_I|$, whereas by \eqref{sizes}
\[
       |E_I||E_{I^+}|-\tau^{31/10}>
                         \tau|E_{I^+}|+\tau_+|E_I| .
\]

Take the determinant obtained by evaluating the chosen polynomials
on the grid $(\alpha_I^r X,\alpha_{I^+}^s Y)_{r,s}$. The coefficient
of the product of their leading monomials is a nonzero multiple
of the determinant of
\[
                  (\alpha_I^{re}\alpha_{I^+}^{sf})_{(r,s),(e,f)} .
\]
For each fixed $e$ the $\tau_+$ second-coordinate vectors form a
Vandermonde basis, and the $\tau$ first-coordinate vectors form
another. Hence this determinant is nonzero. Using any lower term
strictly decreases the product in lexicographic order. The evaluation
determinant is therefore a nonzero polynomial, of total degree
at most $\tau\tau_+(\tau^8+\tau_+^8)\le\tau^{12}$ by \eqref{sizes}.
By Lemma~\ref{matching} it is nonzero at all but $\tau^{30}$ pairs.
Since the chosen functionals vanish on $F'$, this gives the required
independence.
\end{proof}

Take $U_p$ to be the direct sum of
$r=\lceil i y h^{64}/(\tau\tau_+)\rceil$ copies of $U_p^0$.
For a remaining list of length $n\le n_I/y$ in a part,
\[
               4n/r\le 4n_I\tau\tau_+/(i y^2 h^{64})
                           \le \tau^{3+o(1)}\le\tau^{31/10}.
\]
In \eqref{filter} at most $r/4$ summands have $\dim F_j>4n/r$.
Failure of \eqref{test} forces at least $r/2$ of the others to
fail the bound in Lemma~\ref{grid}. Summing over the summands,
at most $2\tau^{30}$ bundles fail. If $n<iyh^{64}/2$ none fail,
since $\dim U_p-\dim F\ge r\tau\tau_+-n\ge iyh^{60}$. Otherwise the number of
failing entries is at most $2J(b+1)\tau^{30}\le nh^{-50}$ by
\eqref{sizes}. This proves \eqref{test}.

\subsection*{Counting the equations across a change of field}
Take a pair in \eqref{near} with $d/2<c\le a$. In a part for
$I$, set $J_1=I$ if $d-c\in I$ and $J_1=I^+$ otherwise. Let $J_2$ denote the
other
interval or copy. The $J_1$-factor of the label uses the same numbering as
the perturbations at depth $c$. Apply
Lemma~\ref{products} to this factor and one copy of the evaluations
at $c$, with
\[
            \lambda=1,\quad R=\tau_{J_1},\quad
            W=W_{J_1},\quad D=n_{J_1}.
\]
Every cyclic interval of $\log\tau_{J_1}$ digits has at least
$\tfrac34\log\tau_{J_1}-O(1)$ places fixed to zero, and
$n_{J_1}\le Q_{J_1}/\tau_{J_1}$. Thus \eqref{powers} bounds the
dimension by
\[
                          h^{O(1)}n_{J_1}\tau_{J_1}^{5/4}.
\]
We may multiply this by the entire binary dimension of the
ambient space of the other factor, which is at most
$O(h\,\tau_{J_2}^{8/5})$. Indeed, after permuting the factors
the sum is contained in the tensor product of this ambient space
with the sum just estimated.

Restoring the copies of $U_p^0$ and using \eqref{copies} at $c$,
we obtain for the part, after dividing by $i^2(1+k/u^2)$,
\begin{align*}
 h^{O(1)}\frac{y}{\tau\tau_+}\frac{x_c}{\tau_{J_1}}\,
                n_{J_1}\tau_{J_1}^{5/4}\tau_{J_2}^{8/5}
 &\le u n_I h^{O(1)}
       \frac{n_{J_1}}{n_I}\tau_{J_1}^{-3/4}\tau_{J_2}^{3/5}\\
 &\le u n_I\,\tau^{-3/20+o(1)} .
\end{align*}
Here $y x_c\le u$ and \eqref{sizes} gives $n_{J_1}/n_I=\tau^{o(1)}$.
All the common maps used at $c$ restrict to common maps on the
part under consideration, since it lies in a single part for $J_1$.
As before, passing to subspaces cannot increase the dimension.

This explains the choice of $8/5$ in the label. If we use
$\lceil\tau^\gamma\rceil$ exponents, the count of monomials in
Lemma~\ref{grid} requires $2\gamma>31/10$. In the last estimate
the unused factor costs $\tau^{\gamma-1+o(1)}$, so we need
$\gamma-1<3/4$. The choice $\gamma=8/5$ meets both requirements.

\begin{proof}[Proof of Theorem~\ref{main}]
For fixed $a,c$ the part sizes sum to $B$ in the layer.
There are $O(\log(b+2))$ choices of $c$ for each $b$ and
$\tau^{-3/20+o(1)}=2^{-3b/2000+o(b)}$. Thus the total contribution
near the leaves is $O(i^2(1+k/u^2)uB)=O(i^2S)$. Together with
Section~\ref{root} and \eqref{separate} this gives \eqref{rankgoal}.

In both halves of the tree we proved \eqref{test} with its
stated exceptions and \eqref{localavoid}. Thus
Lemmas~\ref{firstmap} and~\ref{amplify} give \eqref{prelim}
and \eqref{avoid}, respectively. Proposition~\ref{reductionmain}
now applies with $L=1$, giving
\[
            f(k)=O\left(2^k\left(\frac{k^2}{u}+ku\right)\right)
\]
for every power of two $u$ with $k^{1/3}\le u\le\sqrt{k/L_0}$.
Take the largest such power. Then $u\asymp\sqrt{k}$, so
$k^2/u$ and $ku$ are both of order $k^{3/2}$. This proves the
theorem.
\end{proof}


\begin{thebibliography}{9}
\raggedright
\bibitem{BGQ} A.~D. Barbour, A.~P. Godbole and J. Qian,
\href{https://doi.org/10.1017/S0963548396002829}{\emph{Imperfections in random tournaments}}, Combinatorics, Probability and Computing
\textbf{6} (1997), 1--15.
\bibitem{B} J.~Brakensiek, Y.~Chen, M.~Dhar and
Z.~Zhang, \href{https://doi.org/10.1145/3798129.3800778}{\emph{From random to
explicit via subspace designs with applications to local properties and
matroids}},
Proceedings of the 58th Annual ACM Symposium on
Theory of Computing (2026), 619--630. Full version
\href{https://arxiv.org/abs/2510.13777}{arXiv:2510.13777}.
\bibitem{E} P. Erd\H os, \emph{On a problem in graph theory},
The Mathematical Gazette \textbf{47} (1963), 220--223.
\bibitem{J} J. Jeffries, \emph{Sch\"utte's property for sets of tournaments
and an application to dice games}, \href{https://arxiv.org/abs/2604.08790}{arXiv:2604.08790}.
\bibitem{R} H.~Randriambololona,
\href{https://doi.org/10.1109/TIT.2013.2237944}{\emph{Asymptotically
good binary linear codes with asymptotically good self-intersection spans}},
IEEE Transactions on Information Theory
\textbf{59} (2013), 3038--3045.
\bibitem{SS} E. Szekeres and G. Szekeres, \emph{On a problem of Sch\"utte and
Erd\H os}, The Mathematical Gazette \textbf{49} (1965), 290--293.
\end{thebibliography}
\end{document}